\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks,allbordercolors={0 0 0},bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp Fixed-Time Confidence Exponents for Clipped SGD under Heavy-Tailed Noise},
  pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\reg}{\mathcal R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\rec}{\mathrm{rec}}
\newcommand{\ee}{\mathrm e}
\title{Sharp Fixed-Time Confidence Exponents for\\
Clipped SGD under Heavy-Tailed Noise}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
At the last-iterate rate $T^{-1/2}$ under finite variance, the optimal
powers of $1/\delta$ for horizon-free clipped SGD are $1/2$ for a
preassigned schedule, $1/4$ for adaptive scalar steps uniformly over
dimensions, and $1/6$ for adaptive scalar steps on the line, up to
logarithms. Withholding the failure probability $\delta$ changes these
powers to $1$, $1/2$ and $1/2$, respectively.
We consider smooth convex objectives, one conditionally unbiased
gradient observation per round and a separate guarantee at each
deterministic time. A scalar step may depend on the current observation.

For a bounded conditional central norm moment of order $1<p\le2$, put
$q=p/(p-1)$, $\beta=2/(2q+1)$ and $F=(2q+1)r-2$.
At rate $T^{-r}$ for $\beta<r\le1/q$, the powers with $\delta$
supplied are $F$, $F/q$ and $F/(q+1)$. Agrawal proved the middle value.
Without $\delta$, they are $F/((q+1)r-1)$, $F/[q((q+1)r-1)]$ and
$F/(1-q+q^2r)$. The adaptive rules track recovery at several loss
levels. On the line a randomized interval search further limits the
chance of crossing a minimizer at the specified time.
The preassigned lower bounds allow random schedules and use only
i.i.d.\ additive noise on the line.
All powers vanish for $0\le r\le\beta$, and no finite power suffices
for $r>1/q$. For adaptive rules in a prescribed dimension $d\ge2$,
our bounds for $\beta<r\le1/q$ leave a gap except at $r=1/q$
without $\delta$.
\end{abstract}

\section{The price of an unknown horizon}

Suppose a training budget ends after $T$ gradient calls. The method
must return the point it would query next, and it was never told $T$.
We require a bound for each deterministic $T$ separately. A method
can therefore spend a few rounds recovering from a large update,
provided that any particular round is unlikely to be one of them.
Can it still do so when it is never told how small the failure
probability must be?

\paragraph{Three benchmarks.}
Write $q=p/(p-1)$ for a central noise moment of order $1<p\le2$.
With a known horizon, a linearly decaying step size gives the statistical
rate $T^{-1/q}$ with logarithmic confidence dependence
\cite[Theorem~1]{jiang}. Liu~\cite[Theorem~2]{liu} gives a related
bound with a state-dependent clipping threshold.
Without the horizon, Chezhegov et al.~\cite[Corollary~1]{chez}
obtained the exponent $2/(3q)$ with independent sampling.
Peng, Tang and Jia~\cite[Theorems 2 and 4]{ptj} identified
$\beta=2/(2q+1)$ as the optimal time exponent for a guarantee
simultaneous over all times when the update follows the current
observation. For a separate guarantee at each time their
Theorems~5 and~6 and equation~(13) give
\[
 r-\beta\ \le\ c^\star(r,p)\ \le\ (2q+1)r-2,
 \qquad \beta<r\le 1/q ,
\]
where $c^\star$ is the optimal power of $1/\delta$ when $\delta$ is
supplied. Agrawal~\cite[Theorems 2--4]{ag} proved that
$c^\star=(2+1/q)(r-\beta)$ uniformly over dimensions. His rule
counts recovery rounds after large steps. His lower bound charges
transverse displacements to entries into and exits from states of
high loss. Section~6 of that paper asks about low dimension, schedules
fixed in advance and rules without a confidence input.

\paragraph{Which information changes the exponent?}
For $\beta<r\le1/q$, put $F=(2q+1)r-2$ and $a_0=1-qr$.
The entries below are exact up to logarithms. The uniform column
requires constants independent of dimension. A preassigned schedule
may be drawn at random before the run.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & Preassigned & Adaptive, uniform & Adaptive, line\\
\midrule
With $\delta$ & $F$ & $F/q$ & $F/(q+1)$\\[3pt]
Without $\delta$ & $F/(r-a_0)$ & $F/[q(r-a_0)]$ & $F/(1-qa_0)$\\
\bottomrule
\end{tabular}
\end{center}
Peng, Tang and Jia~\cite[Theorem~5]{ptj} supplied the preassigned
upper bounds. We prove matching converses even for random schedules.
For the uniform bound with $\delta$ we reduce the fourth power of
the logarithm in~\cite[Theorem~3]{ag} to two. On the line the rule
can shorten the current move at a spatial boundary. Randomizing the
rounds assigned to each boundary improves the exponent.

Without $\delta$, a single trajectory must serve all confidence
levels. The lower bounds test its progress and its displacements at
different probabilities. To attain them we keep one record of squared
movements for each of a geometric sequence of loss levels. The
largest level requiring recovery determines the step. This makes
expensive steps infrequent even though they may themselves create
further recovery work. Theorems~\ref{noinput} and~\ref{attainblind}
give the matching bounds.

At $r=1/q$ the optimal adaptive power is $1/q$ in every dimension without
$\delta$. Restricting the scalar coefficients on small
observations by deterministic bounds of cumulative order $T^r$ up to
logarithms forces power one (Theorem~\ref{limited}). For $p=2$ the
difference is between $\delta^{-1/2}$ and $\delta^{-1}$ at the same
$T^{-1/2}$ rate. Section~\ref{interpolate} shows that bounding
the cumulative steps on every realized trajectory leaves the unrestricted
powers attainable. It also gives the exact uniform dependence on a
moment bound for the coefficients.

\subsection{Oracle, updates and risk}

Let $f:\R^d\to\R$ be convex and differentiable with $1$-Lipschitz gradient in Euclidean norm. Fix a minimizer $x^\star$ with $\norm{x^\star}\le1$, set $x_1=0$, and write $G(x)=f(x)-f(x^\star)$.
Let $\mathcal F_{t-1}$ contain the algorithm's private seed and all observations
before draw $t$. The seed is sampled independently of the instance.
We impose the oracle conditions given this whole history, including the seed. Write $\E_{t-1}$ for conditional expectation given this history.
The point $x_t$ is predictable. Its single observation satisfies
\begin{equation}\label{oracle}
 \E_{t-1}g_t=\nabla f(x_t),\qquad
 \E_{t-1}\norm{g_t-\nabla f(x_t)}^p\le1,\qquad 1<p\le2 .
\end{equation}
The conditional law may depend on the history. The lower bounds for
adaptive rules use query-dependent noise. The preassigned lower bounds use noise drawn independently
from the same additive law at every step.

A \emph{scalar rule} knows $p$, the scale bounds and, in the supplied-confidence model, $0<\delta<1$. It has no horizon input and accesses the objective only through the oracle. It uses
\[
 x_{t+1}=x_t-c_tg_t,\qquad 0\le c_t<\infty ,
\]
where $c_t$ is measurable in the history and the current observation. The output after draw $t$ is exactly $x_{t+1}$. A zero observation forces zero displacement.
Write $\clip(g,\lambda)$ for projection onto the Euclidean ball of radius $\lambda$ about zero. Clipped SGD is a scalar rule. Conversely, any scalar rule can use a positive clipping radius by rescaling the step after seeing $g_t$.
If the step size and radius are chosen before the draw, we call them
predictable. A \emph{preassigned} schedule chooses the entire sequence
before the run, possibly at random. In that case the update is exactly
$x_{t+1}=x_t-\eta_t\clip(g_t,\lambda_t)$, with no subsequent adjustment.
All three models charge one oracle call per round, including tests
and rounds with zero displacement. No side information about $f$ is
provided. We count queries and allow exact real arithmetic. We impose
no bound on local computation or random bits and claim no bit complexity.

For a given $r\ge0$, call $c\ge0$ admissible if a family of such rules, indexed by confidence, satisfies
\begin{equation}\label{risk}
 \Pr\!\left\{G(x_{T+1})>C T^{-r}\delta^{-c}\log^\nu(\ee T/\delta)\right\}
 \le\delta
\end{equation}
for every instance, every $\delta$ and every deterministic integer $T\ge1$.
The same rule at a given $\delta$ must work at every $T$. When the rule is given no confidence input, the update maps and the seed
law must also be the same for every $\delta$. They may depend on $p,r$
and the dimension. In either model we evaluate risk separately for
each $(T,\delta)$. We make no assertion at data-dependent stopping times.
The finite constants $C,\nu\ge0$ may depend on $p,r$ but are independent
of the instance, $T$ and $\delta$.
With $\delta$ supplied, let $c^\star(r,p)$ denote the infimum over admissible powers with constants uniform over all finite dimensions. Write $c_d^\star(r,p)$ for the infimum in a prescribed dimension, allowing dependence on $d$. The empty infimum is $+\infty$.

\subsection{Sharp exponents}

Put
\[
 q=\frac p{p-1},\qquad \alpha=\frac1q,\qquad
 \beta=\frac2{2q+1},\qquad F=[(2q+1)r-2]_+ ,
\]
where $[u]_+=\max(u,0)$.

\begin{theorem}\label{main}
For $1<p\le2$ and $0\le r\le\alpha$,
\begin{equation}\label{answers}
 c^\star(r,p)=\frac Fq,\qquad c_1^\star(r,p)=\frac F{q+1}.
\end{equation}
Both powers are attained by rules independent of $r$.
One can take $\nu=2$ in the uniform bound and $\nu=2+1/q$ on the line.
The uniform rule uses predictable step sizes and radii. For each prescribed $d\ge2$,
\begin{equation}\label{gap}
 \frac{F}{q+(q-1)/(q^d-1)}\ \le\ c_d^\star(r,p)\ \le\ \frac Fq .
\end{equation}
For $r>\alpha$ no finite power is admissible, even on the line.
The lower bounds continue to hold for gradients of i.i.d. convex
differentiable sample functions, without a common sample smoothness bound.
\end{theorem}

\begin{samepage}
At the statistical rate $r=\alpha$, the uniform confidence power is $1/q^2=((p-1)/p)^2$.
With $\delta$ supplied, the preassigned power is $F$ in every dimension
(Theorem~\ref{preset}). The last column below gives bounds for the adaptive
two-dimensional problem.
\begin{center}\small
\begin{tabular}{@{}cccccc@{}}
\toprule
$p$ & $r$ & Preassigned & Uniform & $d=1$ & $d=2$\\
\midrule
$2$ & $1/2$ & $1/2$ & $1/4$ & $1/6$ & $[3/14,\,1/4]$\\
$3/2$ & $1/3$ & $1/3$ & $1/9$ & $1/12$ & $[4/39,\,1/9]$\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}

For smoothness and radius bounds $L_f,R>0$ and noise bound $\sigma^p$, put $Q=\max(L_fR,\sigma)$.
Apply the normalized rule to $f(x_1+Ry)/(RQ)$ with observations $g/Q$.
This gives smoothness at most one, noise moment at most one and a factor $RQ$ in the loss bound.
The lower bounds concern the normalized class with positive noise allowance.

\paragraph{How the proofs fit together.}
The uniform exponent in \eqref{answers} agrees with
Agrawal's~\cite{ag}. We give a self-contained proof since the same
construction yields the bounds for each dimension.
Section~\ref{lower} uses the transverse coordinates of the type
introduced in~\cite[Section~4]{ag} for all but the last scale.
For the last scale we adapt the first-crossing argument of
Peng, Tang and Jia~\cite[Proposition~17]{ptj}, charging the time spent
beyond translated targets. This saves a coordinate and works even when
there is no transverse direction.

For the upper bounds, let $b$ be the target gap on a block of length
$n$, and put $h=1/(nb^q)$. A slope of order $b$ can be hidden in
observations of frequency $b^q$. To cover unit distance a rule then needs
to move by order $h$ on some such draws. When $h^2>b$, a single move
may incur too much loss. Section~\ref{blocks} keeps a record of squared
movements, measured in units of $b$. A preassigned schedule drains
this record at a fixed rate. The adaptive rule increases the rate
when the record is large. At a specified endpoint the two failure
bounds scale as $h$ and $h^q$, respectively, up to logarithms.
Section~\ref{potential} converts the record bounds into loss estimates.
On the line, Section~\ref{line} confines possible crossings to a random
set of slots with probability $O(h)$ at any specified time. This further
factor gives $h^{q+1}$. Section~\ref{static} explains why randomizing
an entire schedule in advance cannot reproduce the effect of recovery.
Section~\ref{blind} tests the same trajectory at several confidence
levels to obtain a stronger lower bound when $\delta$ is unknown.
It also quantifies how a bound on the recovery speed affects the result.
Section~\ref{multi} gives the matching adaptive rules without $\delta$.
Their proof controls the expected cost of recovery by the expected
cost of the base steps.

\section{A lower bound in a prescribed dimension}\label{lower}

Fix $d=k+1$ with $k\ge0$ and define
\[
 A_d=\frac{q-1}{2(1-q^{-d})},\qquad
 \gamma_j=\frac{1-q^{j-d}}{2(1-q^{-d})}\quad (0\le j\le d).
\]
Thus $\gamma_0=1/2$, $\gamma_d=0$ and $q\gamma_j-\gamma_{j+1}=A_d$ for $j<d$.
A typical step has to be charged to one of $d$ scales. A small step
can be paid for by the frequency of progress draws. Each larger step
either moves a transverse coordinate too far or crosses a set of
translated targets. The recurrence above gives the same power of $b$
for each of these latter charges.

\begin{lemma}[Progress bound]\label{progress}
Let $N\ge1$, $w_t=(N/t)^{1/2}$ and let $b>0$ be sufficiently small depending on $p,d$. Suppose a scalar rule satisfies $\Pr\{G(x_{t+1})>bw_t\}\le\delta$ for every admissible instance in $\R^d$ and each $1\le t\le N$. Then
\begin{equation}\label{budget}
 \frac{1-\delta}{2}\le C_{p,d}
 \bigl(Nb^{q+1/2}+\delta+N\delta b^{q-A_d}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Set $D_j=b^{\gamma_j}$ and $s_j=b/D_j$ for $0\le j\le k$. We have $D_0=\sqrt b$ and $s_j^2\le b$.
For $s>0$ let $H_s$ be the integral from zero of $\clip(\cdot,s)$ on the line, so $H_s(z)=z^2/2$ for $|z|\le s$ and $H_s(z)=s|z|-s^2/2$ otherwise.

\smallskip\noindent\emph{Coupled instances.}
Use coordinates $(X,Y_0,\ldots,Y_{k-1})$ and put $m_0=8b$.
The far objective is
\[
 H_{m_0}(X-1)+\sum_{j<k}H_{s_j}(Y_j).
\]
For each $u\in[0,1/2]$, keep the transverse terms and replace the horizontal term by the function with minimum zero at $u+m_0$ and derivative
\[
 l_u(X)=\max\{-m_0,\min(s_k,X-u-m_0)\}.
\]
All derivatives in their own coordinates are nondecreasing and $1$-Lipschitz. Summing squared differences proves global $1$-smoothness. The indicated minimizers have norm at most one.

Write $l$ for the horizontal derivative, $l_-=\min(l,0)$ and $l_+=\max(l,0)$.
Take $P=K m_0^q$, $Q_j=K s_j^q$, where $K$ depends only on $p,d$. At each round draw a fresh type, independently of the past, with the following mutually exclusive outcomes.
\begin{itemize}\setlength{\itemsep}{2pt}
\item With probability $P$, the progress type $\mathsf P$ returns $(l_-,\xi m_0,\ldots,\xi m_0)/P$ with one fresh fair sign $\xi$.
\item For $j<k$, type $j$ has probability $Q_j$ and returns only the transverse component $H'_{s_j}(Y_j)/Q_j$.
\item Reserve two horizontal types with probabilities $P$ and $Q_k$. The first returns $l_+/P$ on the far instance and the second returns $l_+/Q_k$ on translated instances. Each returns zero where unused.
\item The remaining mass returns zero.
\end{itemize}
The mean is the gradient. Since $q(p-1)=p$, the raw $p$th moment is at most $(d^{p/2}+d+1)K^{1-p}$ at every query. Jensen's inequality and the triangle inequality bound the central moment by $2^p$ times this quantity. Choose $K$ large enough for \eqref{oracle}, then $b$ small enough that the probabilities fit. All instances can share the seed, types and signs.
In fact the observations are gradients of i.i.d. convex differentiable
sample functions. For the progress type, integrate the nondecreasing
function $l_-/P$ and add a linear transverse term. Each remaining type
integrates a nondecreasing derivative in at most one coordinate.
The sample smoothness constants need not be uniform in $b$.

\smallskip\noindent\emph{Entries and exits.}
In the far process let $M_0=0$, $M_t=\min(1/2,\max(M_{t-1},X_{t+1}))$ and $L_t=M_t-M_{t-1}$.
Only $\mathsf P$ can increase $M_t$. On this type every absolute transverse displacement dominates $L_t$, even if the scalar depends on the sign.
Set $B_{j,0}=\varnothing$ and $B_{j,t}=\{H_{s_j}(Y_{j,t+1})>bw_t\}$ for $j<k$.
For nonincreasing deterministic weights $1\ge v_t\ge0$ we have
\begin{equation}\label{entries}
 \sum_{t=1}^N v_t\Pr(B_{j,t}\setminus B_{j,t-1})
 \le\delta v_1+\delta(P+Q_j)\sum_{t=1}^N v_t .
\end{equation}
Indeed, with $p_t=\Pr(B_{j,t})\le\delta$, weighted entries minus weighted exits equal
$v_Np_N+\sum_{t<N}(v_t-v_{t+1})p_t\le\delta v_1$.
The decreasing threshold cannot cause an exit. A fresh type $\mathsf P$ or $j$ is necessary, which bounds the weighted exits.

Let $v_{j,t}=\min(1,4D_jw_t)$.
At a good endpoint the linear lower bound on $H_{s_j}$ gives $|Y_{j,t+1}|\le(3/2)D_jw_t$.
Two consecutive good endpoints imply $L_t\le v_{j,t}$ since $w_{t-1}\le\sqrt2\,w_t$, the initial position is zero and $L_t\le1/2$.
Thus $L_t>v_{j,t}$ requires entry or a progress draw from a bad state. Layering the increasing allowances gives
\begin{equation}\label{layers}
 L_t\le v_{0,t}\ind_{\{\mathsf P\text{ at }t\}}
 +\sum_{j<k}v_{j+1,t}\ind_{\{L_t>v_{j,t}\}}
 +(L_t-v_{k,t})_+ .
\end{equation}
By \eqref{entries}, the expected sum over time for layer $j<k$ is at most
$\delta v_{j+1,1}+\delta(2P+Q_j)\sum_t v_{j+1,t}$.

\smallskip\noindent\emph{Charging the last displacement.}
For each fixed $u$, the far and translated transcripts coincide through the draw that first takes $X$ strictly above $u$. All earlier queries have $X\le u$, where both horizontal derivatives equal $-m_0$.
For a given far path the interval
\[
 (M_{t-1},\,M_t-4D_kw_t)
\]
has length $(L_t-v_{k,t})_+$, with an empty interval counted as zero. Each $u$ in it has its first crossing on that update. The translated horizontal loss to the right of its minimum is at least
\[
 s_k(4D_kw_t-m_0)-s_k^2/2
 \ \ge\ 4bw_t-8b^{3/2}-b/2\ >\ bw_t .
\]
The event of being to the right with horizontal loss above $bw_t$ was false just before crossing. Its marginal probability is at most $\delta$, and only the translated positive type can produce an exit. Applying the entry calculation with unit weights and integrating over $[0,1/2]$ gives
\[
 \E\sum_{t=1}^N(L_t-v_{k,t})_+
 \le \tfrac12\delta(1+NQ_k).
\]
The integrand can be taken to be the indicator of the displayed
interval on the far path. It is jointly measurable in the path and $u$,
so Tonelli's theorem applies. This integrates a bound for each fixed instance and also works for $k=0$.

Far success at $N$ forces $X_{N+1}>1/2$, since $m_0/2-m_0^2/2>b$.
Hence $\E M_N\ge(1-\delta)/2$. Sum \eqref{layers} and use
$\sum_t w_t\le2N$, $\sum_t v_{j,t}\le8ND_j$ and
$Q_k=K b^{q-A_d}$. For $j<k$, $Q_jD_{j+1}=Q_k$.
These bounds give \eqref{budget}.
\end{proof}

\subsection{Choosing the dimension before the horizon}

Suppose $\beta<r\le\alpha$ and $0\le c<F/(1+2A_d)$. Choose
\[
 z=\frac{1+2A_d}{2q+1},\qquad
 \beta<u<r-zc,\qquad \delta=N^{-z},\qquad b=N^{-u}.
\]
At each $t\le N$ the threshold in \eqref{risk} divided by $bw_t$ is at most
$C N^{u-r+zc}\log^\nu(\ee N^{1+z})$, since $r\le1/2$.
This tends to zero uniformly in $t$. With this single confidence input the same rule must therefore satisfy the hypotheses of Lemma~\ref{progress} for all large $N$.
But $1-u(q+1/2)<0$ and $1-z-u(q-A_d)<0$, the latter because $1-z=\beta(q-A_d)$.
The right side of \eqref{budget} tends to zero, a contradiction.

For $d=1$, $A_1=q/2$ gives the line lower bound. In general
\[
 1+2A_d=q+\frac{q-1}{q^d-1}.
\]
Given any $c<F/q$, first choose a finite $d$ such that
$q^d>1+(q-1)c/(F-qc)$ and then let $N$ grow in that dimension.
Even dimension-dependent prefactors and logarithmic powers cannot rescue such a common $c$. For $r\le\beta$, the lower bound zero holds by definition.

For completeness, take $a=1/(8T)$, $s=a^{1/q}/2$ and
$f(x)=H_s(x-1)$ on the line. Use the sample loss $f/a$ with probability
$a$ and zero otherwise, using fresh coins. The gradient is unbiased
and the central moment at every query is at most
$s^p(a^{1-p}+1)\le2^{1-p}$. With probability at least $1-Ta=7/8$
all replies are zero. A scalar rule then stays at zero with gap at least $s/2$.
Taking $\delta=1/2$ excludes $r>1/q$. The same construction on one
coordinate works in every dimension.

\section{Adaptive clipping and recovery}\label{blocks}

The two clipping scales below correspond to the ordinary and recovery
scales in Agrawal~\cite[Algorithm~1]{ag}. We work in dyadic blocks and
let a real-valued record set the recovery step itself. It also tells the
line search when to leave an interval.

For a dyadic index $n=1,2,4,\ldots$, set $m=1$ for the preassigned
schedule, $m=q$ for the adaptive uniform rule, and $m=q+1$ for the
line search. Put $k=2$ in the first two cases and $k=1$ on the line.
Suppress the subscript $n$ in
\begin{equation}\label{params}
\begin{aligned}
 \ell&=\log(10^{100}n^{100}/\delta^{10}),&
 \epsilon&=10^{-10}\ell^{-k},\\
 b&=\min\{n^{-\beta},n^{-1/q}\delta^{-1/(qm)}\},&
 h&=\frac1{nb^q}=\max\{n^{-1/(2q+1)},\delta^{1/m}\}.
\end{aligned}
\end{equation}
Here $b$ is the target loss scale and $\sqrt b\le h\le1$.
Call a block early if $h^2=b$ and late otherwise. In a late block $h^m=\delta$.
We use $u\lesssim v$ for $u\le C v$ with an absolute constant unless otherwise specified.

\subsection{The update}

Define a base step size $a$ and a recovery ceiling $D$ by
\[
 a=\epsilon h b^{q-1},\qquad
 D=\begin{cases}a&m=1,\\
 \epsilon b^{q-1}h^{2-q}&m>1.
 \end{cases}
\]
Start each block with record $V=0$. At step $i$, before the draw, choose
\[
 (\eta_i,z_i)=
 \begin{cases}
   (\min(V_i,D),\,b/h) & \text{if }m>1,\ h^2>b,\ V_i\ge a
                           \quad\text{(recovery)},\\
   (a,b) & \text{otherwise (base)} .
 \end{cases}
\]
Set $\lambda_i=4z_i^{1-q}$, $C_i=\clip(g_i,\lambda_i)$ and propose $x_i-\eta_i C_i$.
Both unprojected rules accept this proposal. The line search may project it onto a fixed interval containing $x_i$. In either case use the cost of the full proposal,
\begin{equation}\label{record}
 W_i=\eta_i^2\norm{C_i}^2,\qquad A_i=W_i/b,\qquad
 V_{i+1}=[V_i+A_i-\eta_i]_+ .
\end{equation}
Early blocks can discard the record. With $m=1$ the record is only
used in the analysis, and every step is a base step. In recovery, the smaller clipping radius permits a larger step size while keeping the same movement bound. Indeed
\[
 \frac Da\le h^{1-q},\qquad D\le\epsilon b(b/h)^{q-2}\le\epsilon b,
 \qquad a\le\eta_i\le D,\qquad \eta_i\lambda_i\le4\epsilon h .
\]
For any interval write $S=\sum\eta_i$ and $H=\sum_{i\in\rec}\eta_i$, summing only recovery steps in $H$. Since $V_i\ge\eta_i$ during recovery, \eqref{record} gives
$H\le V_{\rm start}+\sum A_i$. On prefixes, $H\le\sum A_i$ and $S$ is at most $H$ plus $a$ times the length.

\subsection{Conditional estimates}

For adapted scalars $Y_i$ write $\bar Y_i=\E_{i-1}Y_i$ and $\overline{Y_i^2}=\E_{i-1}Y_i^2$.
On a deterministic interval, for fixed $K,\rho,u>0$, each applicable inequality below fails with probability at most $\ee^{-u}$, conditionally on the starting history.
\begin{equation}\label{tests}
\begin{aligned}
 \sum Y_i&\le2\sum\bar Y_i+Ku &&(0\le Y_i\le K),\\
 \sum Y_i&\le\sum\bar Y_i+K^{-1}\sum\overline{Y_i^2}+Ku
                         &&(|Y_i|\le K),\\
 \sum Y_i&\le\sum\bar Y_i+\rho\sum(Y_i^2+\overline{Y_i^2})+u/\rho
                         &&(Y_i\in L^2).
\end{aligned}
\end{equation}
For the first two, use $\ee^v\le1+2v$ on $[0,1]$ and $\ee^v\le1+v+v^2$ on $[-1,1]$ at $v=Y_i/K$. For the third use $\ee^{v-v^2}\le1+v+v^2$ on $\R$, which follows from the second inequality on $[-1,1]$ and the bound by one outside. At $v=\rho Y_i$ this gives
\[
 \E_{i-1}\exp\{\rho(Y_i-\bar Y_i)-\rho^2(Y_i^2+\overline{Y_i^2})\}\le1 .
\]
In each case use $1+x\le\ee^x$, iterate the conditional bounds on the product and apply Markov's inequality at $\ee^u$.

Let $e_i=C_i-\nabla f(x_i)$. Whenever $\norm{\nabla f(x_i)}\le2$, clipping with predictable $0<z_i\le1$ gives
\begin{equation}\label{clip}
 \norm{\E_{i-1}e_i}\le z_i,\qquad
 \max\{\E_{i-1}\norm{C_i}^2,\E_{i-1}\norm{e_i}^2\}\le12 z_i^{2-q}.
\end{equation}
Indeed, for noise $\xi_i=g_i-\nabla f(x_i)$ the clipping loss is bounded by
$\norm{\xi_i}\ind_{\{\norm{\xi_i}>\lambda_i/2\}}$. Its conditional mean is at most $(\lambda_i/2)^{1-p}\le z_i$.
Conditional Minkowski gives $(\E_{i-1}\norm{g_i}^p)^{1/p}\le3$.
Since $\norm{C_i}\le\lambda_i$, the second moment of $C_i$ is at most
$3^p\lambda_i^{2-p}\le12z_i^{2-q}$. Projection gives
$\norm{e_i}\le\min(\norm{\xi_i},2\lambda_i)$. Use
$(q-1)(2-p)=q-2$ for both estimates.
Since $a b^{2-q}=\epsilon hb$ and $D(b/h)^{2-q}\le\epsilon b$,
we obtain
\begin{equation}\label{cost}
 \max\{\E_{i-1}W_i,\eta_i^2\E_{i-1}\norm{e_i}^2\}
 \le12\epsilon b\eta_i
 \begin{cases}h&\text{on base steps},\\1&\text{in recovery}.\end{cases}
\end{equation}

\subsection{Staying near a minimizer}

Run either unprojected rule on $[n,2n)$ for successive dyadic $n$, carrying over the iterate and resetting only the record. Multiply each tested increment by the predictable indicator that every query through $i$ lies within distance two of $x^\star$.
This retains the update that could cause the first exit.
With $u=\ell$, the first test in \eqref{tests} applied to $W_i\le16\epsilon^2h^2$ gives, on every interval within a block up to and including that update,
\begin{equation}\label{interval}
 \sum W_i\le128\epsilon b(hS+H)+16\epsilon^2 h^2\ell .
\end{equation}
On the line this test needs no stopping because the search stays in $[-1,1]$.

For an unprojected block prefix write $J_0=\sum W_i/b$. Then $H\le J_0$ and $S\le na+J_0=\epsilon/b+J_0$. Substitution gives
\[
 (1-256\epsilon)J_0\le(128+16\ell)\epsilon^2 h/b .
\]
Thus $S\le2\epsilon/b$ and $H\le J_0\le600\epsilon^2\ell h/b$.
For distance control we need just one maximal test per block. For
$n=2^j$ set $u_j=\log(1000(j+1)^2/\delta)$. The second inequality of
\eqref{tests} holds on all prefixes at once with failure probability at
most $\ee^{-u_j}$, by stopping its nonnegative exponential supermartingale
at the first violation. Apply it to the stopped variables $2\eta_i\ip{e_i}{x^\star-x_i}$ with $K=32\epsilon h$.
Indeed $\eta_i\norm{e_i}\le6\epsilon h$.
By \eqref{clip} and \eqref{cost} the sum of absolute conditional means is at most $4b(S+H/h)$ and the conditional squares sum to at most $1024\epsilon b(hS+H)$.
In the squared-distance expansion the true gradient contributes a nonpositive term by convexity. The total increase is therefore at most
\[
 600\epsilon^2\ell h+36b(S+H/h)+32\epsilon h u_j
 \le 200\epsilon(1+u_j).
\]
Write $v=1+\log(1/\delta)$. Then $\ell_{2^j}\ge j+v$ and
$1+u_j\le 8v+2\log(j+1)$. Since
$\sum_{j\ge0}v/(j+v)^2\le2$ and
$\sum_{j\ge0}\log(j+1)/(j+1)^2\le3$ (use $\log x\le\sqrt{x}$),
the total increase is less than one. The initial squared distance is at
most one, so a first exit is impossible on the event $\reg$ that all
these tests hold. Over the dyadic blocks,
$\Pr(\reg^c)\le\sum_{j\ge0}(2^{2j}\ee^{-\ell_{2^j}}+\ee^{-u_j})<\delta/100$.
The use of a single prefix test for distance is what permits the
choice $k=2$ above.

\subsection{The record at a deterministic endpoint}

For every suffix ending at a specified update $t$ we seek
\begin{equation}\label{suffix}
 \sum W_i\le b(1+S).
\end{equation}
In an early block this follows from \eqref{interval} with $H=0$ and $h^2=b$. In a late block, summing \eqref{record} shows that $V_{t+1}\le1$ suffices.

For the unprojected rules we analyze an auxiliary record, using the actual raw observations with the auxiliary record's own predictable rates and clipping radii. Multiply its costs by the radius indicator used above. It agrees with the actual record on $\reg$, while its conditional cost estimate holds on every history. We use $V$ for this auxiliary record in the next lemma. For projected motion on the line we can use the actual record.

\begin{lemma}\label{fixed}
In a late block of length at most $M_0$ starting from zero record, at any deterministic relative update $t$,
\begin{equation}\label{tail}
 \Pr(V_{t+1}>1)\le16\epsilon(1+\log M_0)h^{\min(m,q)} .
\end{equation}
The bound holds conditionally on the starting history and allows setting the record to zero on inactive rounds after motion ends.
\end{lemma}

\begin{proof}
If $V_i<a$, then $\E_{i-1}V_{i+1}\le B_0=12a^2 b^{1-q}$ by \eqref{clip}. Otherwise $\eta_i=\min(D,V_i)$, including the case $D=a$.
The positive part is redundant, so \eqref{cost} gives
$\E_{i-1}V_{i+1}\le V_i-3\min(D,V_i)/4$.
Both inequalities persist when an inactive round resets the record to zero.

For each deterministic $s\le t$ in the block define
\[
 Z_i=\ind_{\{V_s<a,\ V_j\ge a\ \text{for }s<j<i\}}V_i,\qquad s<i\le t+1 .
\]
We have $\E Z_{s+1}\le B_0$ and
$\E_{i-1} Z_{i+1}\le Z_i-(3D/4)\min(Z_i,1)$, since $D\le1$ and a visit below $a$ kills the process at the next update.
Concavity makes $\E\min(Z_i,1)$ nonincreasing. Each of these expectations dominates $\Pr(Z_{t+1}>1)$.
Summing the drift and retaining $\E Z_{t+1}$ gives
\[
 (1+3(t-s)D/4)\Pr(Z_{t+1}>1)\le B_0 .
\]
There is a last $s$ with $V_s<a$, since the record starts at zero.
Summing over the possible indices and comparing with an integral
bounds the probability by
\[
 B_0\left(1+\frac4{3D}\log(1+3(M_0-1)D/4)\right).
\]
Now $B_0/D=12\epsilon h^{\min(m,q)}$ and $D\le1$ give \eqref{tail}.
All expectations here may be taken conditionally at block start. No estimate conditions on $\reg$.
\end{proof}

\subsection{Bias inherited from earlier steps}

Recovery on an interval can be triggered by movements before the interval began. To control this extra bias, unroll \eqref{record} from the block start. In a late block, \eqref{interval} and $H\le S$ give
\[
 V_j=\max_{s\le j}\left[\sum_{i=s}^{j-1}(W_i/b-\eta_i)\right]_+
 \le16\epsilon^2h^2\ell/b,
\]
where $s$ ranges over block indices. The identity follows by extending all suffixes by one increment and including the empty suffix.
Using $H\le V_{\rm start}+\sum W_i/b$ once more and absorbing $128\epsilon H$ yields
\[
 H\le256\epsilon hS+64\epsilon^2\ell h^2/b,\qquad H\le S .
\]
These bounds hold for early blocks as well, since then $H=0$. In particular
\begin{equation}\label{bias}
 \frac{bH}{h}\le256\epsilon bS+
 \min\{bS/h,64\epsilon^2\ell h\}
 \le256\epsilon bS+8\epsilon\sqrt{\ell bS}.
\end{equation}
For $bS$ bounded, this makes the total bias $b(S+H/h)$ of order at most $\sqrt{b(1+S)}$.

\section{From suffix estimates to the last iterate}\label{potential}

The comparison below adapts the potential of Peng, Tang and Jia~\cite[Appendix D]{ptj}.
The total step size on a future interval is random. We first test deterministic candidates for that total, then select one on the event where all tests hold.

Consider a deterministic window $[\tau,T]$ meeting at most two adjacent unprojected blocks, or contained in one projected block on the line. Let $B$ be the minimum value of $b$ and $L$ the larger value of $\ell$ on the window. Adjacent $b$ values have ratio at most two.
Put $S_i=\sum_{t=i}^T\eta_t$, $S_{T+1}=0$.
Assume $\norm{x_i-x^\star}\le2$ through the end of the window and $S_\tau\le5/B$. In each block met by
the window, assume \eqref{interval} on every subinterval from the block
reset through its last update in the window, including intervals before
$\tau$. Require \eqref{suffix} for every suffix of each block portion
ending at that portion's last update. Then, with $R_t=\eta_t^2(\norm{e_t}^2+\E_{t-1}\norm{e_t}^2)$, every suffix satisfies
\begin{equation}\label{tails}
 \sum_{t=i}^T\eta_t\norm{\E_{t-1}e_t}\le3BS_i+\sqrt{BS_i/L},
 \quad \sum_{t=i}^T R_t\le8B(1+S_i).
\end{equation}
For the first bound apply \eqref{clip} and \eqref{bias} on each
portion. Use $b\le2B$, $L\le2\ell$ on either portion and
$\epsilon\le10^{-10}/\ell$. For the second,
$\eta_t^2\norm{e_t}^2\le2W_t+8\eta_t^2$ and \eqref{cost} give
$R_t\le2W_t+20\epsilon b\eta_t$. Sum and apply \eqref{suffix}
separately on the at most two portions.

\begin{lemma}[Comparison on a window]\label{compare}
Let $z$ be a bounded comparator known at the window start, feasible for the projection if used. With at most $(T-\tau+2)^2$ additional tests of failure probability $\ee^{-L}$ each, the preceding conditions imply
\begin{equation}\label{last}
 G(x_{T+1})\le C_0\left(G(z)+
 \frac{\norm{x_\tau-z}^2}{1+S_\tau}+BL^2\right)
\end{equation}
with $C_0=400$.
\end{lemma}

\begin{proof}
For each deterministic integer $j=0,\ldots,T-\tau+1$, set $y_\tau=z$ and define
\[
 \begin{aligned}
 U_i&=1+j-\sum_{t=\tau}^{i-1}\eta_t, &
 Y_i&=\frac{\eta_i}{U_i}\ip{e_i}{y_i-x_i},\\
 y_{i+1}&=(1-\eta_i/U_i)y_i+(\eta_i/U_i)x_{i+1}.
 \end{aligned}
\]
When $U_i<1$ instead freeze $y_i$ and set $Y_i=0$, without dividing by $U_i$.
Apply the third test of \eqref{tests} on every prefix for every fixed $j$, with $u=L$ and $\rho=1/(48BL)$. The multiplier of $e_i$ is predictable. Bounded movements on finite windows, bounded comparators and Lipschitz gradients ensure square integrability even outside the radius event.

After testing, take $j=\lceil S_\tau\rceil$, which is in the grid since $\eta_i\le1$.
Then $U_i=\zeta+S_i$ with $1\le\zeta<2$. All conditional quantities below are those of the tested members evaluated at this index. No conditional expectation uses knowledge of the selection.
Summation by parts in \eqref{tails} yields
\begin{equation}\label{parts}
 \sum_i R_i/U_i\le8BL,\qquad
 \sum_i\eta_i\norm{\E_{i-1}e_i}/\sqrt{U_i}\le 2\sqrt{BL} .
\end{equation}
Indeed, for weights $U_i^{-a'}$ with $a'=1$ or $1/2$, the coefficient on a later tail, multiplied by $U_i^{a'}$, is
$1-(U_i/U_{i-1})^{a'}\le a'\log(U_{i-1}/U_i)$.
Use $1+\log(U_\tau/U_T)\le L$, as $U_\tau\le7/B$ and
$B\ge n^{-1/q}$ for the larger dyadic index. This gives $8BL$ for
the square tail and at most $\sqrt{BL}$ for the square-root term in the
bias tail. The linear term contributes at most
$3B\sum_i\eta_i/\sqrt{U_i}\le6B\sqrt{S_\tau}$ by integration,
and $6B\sqrt{S_\tau}\le\sqrt{BL}$ since $S_\tau\le5/B$ and $L\ge230$.

Let $x^+=\Pi(x-\eta(\nabla f(x)+e))$, with $\Pi$ the identity or interval projection. For feasible $y$,
\begin{equation}\label{proj}
 \eta(f(x^+)-f(y))+\tfrac12\norm{x^+-y}^2
 \le\tfrac12\norm{x-y}^2+\eta\ip{e}{y-x}+\eta^2\norm e^2 .
\end{equation}
Combine $\ip{x^+-x+\eta(\nabla f(x)+e)}{y-x^+}\ge0$ with smoothness at $x^+$ and the convex tangent bound at $y$, both based at $x$. The remainder
$-(1-\eta)\norm{x^+-x}^2/2+\eta\ip e{x-x^+}$ is at most $\eta^2\norm e^2$ because $\eta\le1/2$.

Write $P_i=G(y_i)+\norm{x_i-y_i}^2/(2U_i)$ and $M=\max_{\tau\le i\le T+1}P_i$.
The distance term at $i+1$ equals $(1-\eta_i/U_i)\norm{x_{i+1}-y_i}^2/(2U_i)$.
Convexity in the recursion for $y_{i+1}$ and \eqref{proj} divided by $U_i$ therefore give
\[
 P_{i+1}\le P_i+Y_i+\eta_i^2\norm{e_i}^2/U_i .
\]
On each prefix, \eqref{parts} yields
\[
 \sum\bar Y_i\le2\sqrt{2MBL}\le M/6+12BL,\qquad
 \sum(Y_i^2+\overline{Y_i^2})\le16MBL .
\]
For the conditional square, first take out the predictable multiplier
and only then bound $\norm{x_i-y_i}^2\le2MU_i$ pathwise.
The square term in \eqref{tests} costs at most $M/3$, while
$L/\rho=48BL^2$. Thus
\[
 M\le P_\tau+M/2+(20L+48L^2)B\le P_\tau+M/2+50BL^2
\]
since $L\ge100\log 10$.
Smoothness at $y-\nabla f(y)$ implies $\norm{\nabla f(y)}^2\le2G(y)$, whence $G(x)\le2G(y)+\norm{x-y}^2$.
Since $U_{T+1}<2$, we have $G(x_{T+1})\le4P_{T+1}$. This proves \eqref{last}.
\end{proof}

\subsection{The two unprojected rules}

Let $n\le T<2n$, $n\ge2$. Take $\tau=n/2$ and $z=x^\star$. The entire preceding block contributes at least $\epsilon_{n/2}/b_{n/2}$, so the prefix bounds on $\reg$ give
$\epsilon_n/(2B)\le S_\tau\le5/B$ with $B=b_n$.
Only the two deterministic endpoints $n-1$ and $T$ require \eqref{suffix}.
At a late endpoint use Lemma~\ref{fixed} with the corresponding block length and $h^{\min(m,q)}=\delta$. At an early endpoint \eqref{interval} suffices.
The two tail probabilities, $\Pr(\reg^c)$ and the grid cost $(2n+1)^2\ee^{-L}$ sum to less than $\delta$ by \eqref{params}.
Consequently \eqref{last} gives, with probability at least $1-\delta$,
\begin{equation}\label{uniform}
 G(x_{T+1})\lesssim\log^2(\ee T/\delta)
 \min\{T^{-\beta},\,T^{-1/q}\delta^{-1/(qm)}\},\qquad m\in\{1,q\}.
\end{equation}
For $T=1$ radius control and smoothness suffice.

For $\beta\le r\le\alpha$ put $\theta=(r-\beta)/(\alpha-\beta)=qF\in[0,1]$.
Using $\min(u,v)\le u^{1-\theta}v^\theta$ gives the power $\theta/(qm)=F/m$.
Below $\beta$ the first term suffices. This proves the uniform upper bound in \eqref{answers}, the upper
bound in \eqref{gap} and the upper bound in Theorem~\ref{preset} when
the schedule knows $\delta$.

\section{Randomized interval search on the line}\label{line}

In one dimension, projecting a proposal onto an interval containing the current iterate only shortens the displacement. Thus the projected update is a permitted scalar step.
We use this fact to confine possible crossings of the minimizer to a few spatial intervals. Their endpoints are fixed in advance because the conditional oracle may depend on the seed.

\subsection{Epoch schedule}

Use successive dyadic epochs with \eqref{params} at $m=q+1$. Define
\[
 L_0=\lceil b^{-q}/\epsilon\rceil,\qquad
 J=\lceil2/h\rceil,\qquad \Delta=2/J\in[2h/3,h].
\]
All iterates stay in $[-1,1]$.
A derivative test holds the point fixed for $L_0$ draws and averages observations clipped at $4b^{1-q}$.
Conditionally at test start the error is at most $2b$ except with probability $2\ee^{-\ell}$. Indeed \eqref{clip} bounds the bias by $b$. The second test in \eqref{tests} for both signs of $C_i$, with $K=256b^{1-q}$, gives remaining error at most $b/4+256\epsilon\ell b\le b$.

An epoch has $(1+6J)L_0$ rounds. Carry the iterate from one epoch to the next and take zero steps on all unused rounds.
\begin{enumerate}
\item Test the initial point. If the estimate has magnitude at most $4b$, stay there for the epoch. Otherwise orient the line so the estimate is negative, reflecting both coordinates and observations if necessary. On accurate tests the point is strictly left of the chosen minimizer in oriented coordinates.
\item After the test reserve $2J$ slots of $3L_0$ rounds each. With a seed offset $O$ uniform on $\{0,\ldots,J-1\}$, assign endpoint $R_j=-1+j\Delta$ to slot $O+j$ for $1\le j\le J$. Skip endpoints at or left of the initial point.
\item In each used slot, let $l$ be the entering point and $R$ its assigned endpoint. Run the projected block of Section~\ref{blocks} on $[l,R]$ from zero record for $L_0$ updates. In a late block continue while $V\ge a$ for at most $L_0$ more updates. Stay fixed for the remainder of the first $2L_0$ rounds. Test the resulting point $x$ in the last $L_0$ rounds.
\item End the search for this epoch if $R-x>h$, the oriented estimate is at least $-4b$, or this is the last endpoint. Otherwise continue to the next slot.
\end{enumerate}
The first used interval has length at most $\Delta$. Every subsequent one has length at most $h+\Delta\le2h$, even on inaccurate histories. The test averages govern decisions only. No update takes the average as its direction.

\subsection{Uniform controls within slots}

Impose \eqref{interval}, accuracy of the derivative tests, and the tests of Lemma~\ref{compare} on every motion subwindow. For each subwindow use both its initial point and the projection of $x^\star$ onto the slot as comparators.
On a motion prefix, $S\le2L_0a+H\le4h/b+H$. Since $bH\le\sum W_i$, substitution into \eqref{interval} gives
\[
 S\le5h/b,\qquad H\le2000\epsilon\ell h^2/b .
\]
In a late block the extra $L_0$ rounds cannot all be recovery steps, since $L_0a\ge h/b>H$. Thus motion ends with $V<a\le1$ and \eqref{suffix} holds at that random end. In an early block it follows directly from \eqref{interval}.

For all motion subintervals $I$ impose the second test in \eqref{tests} on both signs of $\eta_i e_i$ in oriented coordinates, with $K=h/(100\ell)$.
Here $|\eta_i e_i|\le6\epsilon h$ and the conditional squares sum to at most $400\epsilon h^2$ by \eqref{cost} and the prefix bounds. With $H$ taken over the motion prefix through $I$, we obtain
\begin{equation}\label{signed}
 \left|\sum_I\eta_i e_i\right|
 \le b\sum_I\eta_i+bH/h+(40000\epsilon\ell+1/100)h
 \le b\sum_I\eta_i+h/20 .
\end{equation}

For probability accounting, extend the motion by zero rates after it ends and use the resulting tests only on windows contained in the motion. The decision to continue is predictable.
The slot interval is known at slot start and each subwindow's initial point is known at its start. Thus the tests can be imposed conditionally, including the offset in the history.
Counting pairs of window endpoints, grid members, prefixes and the other tests gives at most $10^4J(2L_0+2)^4$ tests per epoch. Since $J\le3n$ and $L_0\le2n/\epsilon$, substitution in \eqref{params} gives
\[
 10^4J(2L_0+2)^4\ee^{-\ell}\le\delta/(100n^2)
\]
using $4\log\ell\le0.1\ell$ for $\ell\ge100\log10$.
Call their simultaneous success over all epochs the regular event. Its failure probability is below $\delta/10$.

\subsection{Accuracy at epoch ends}

On the regular event each used slot starts with strictly negative derivative.
If its interval contains a minimizer, the projection of $x^\star$ there is a minimizer. Applying \eqref{last} at motion end with that comparator, $S\ge h/b$ and initial distance at most $2h$ gives $G(x)\lesssim b\ell^2$.
If the terminal estimate is at least $-4b$ and the derivative is nonpositive, then $|f'(x)|\le6b$, so convexity gives $G(x)\le12b$.
A positive terminal derivative implies that the interval contains a minimizer. The small estimate at epoch start likewise costs at most $12b$.

The remaining possibility is a lag $R-x>h$ with the minimizer to the right of $R$. If some motion query has $|f'|\le10b$, its gap is at most $20b$. Apply \eqref{last} from that query, using the query itself as comparator, to get the desired bound at motion end.
Otherwise every motion query has $f'<-10b$. By \eqref{signed} the sum of proposed signed moves on any subinterval is at least $9b\sum_I\eta_i-h/20$.
After the last visit to $R$, only projection at the left can alter proposals, increasing them. Thus the lag is at most $h/20$. Without a visit to $R$ the total displacement would be at least $9h-h/20>2h$, which is impossible.
The last endpoint is $1$, so this exhausts the termination cases. Every epoch consequently ends with gap $O(b\ell^2)$ regardless of its starting gap.

\subsection{Accuracy at a specified round}

On the regular event successive used slots start at nondecreasing points left of $x^\star$ in oriented coordinates. Their starting gaps are bounded by the epoch's initial gap. Throughout a slot with $R\le x^\star$ the same bound holds.
A used slot with $R>x^\star$ must have
\[
 x^\star<R\le x^\star+2h .
\]
There are at most three such grid indices in each orientation, fixed by the instance. At motion end \eqref{last} with comparator $l$ bounds the gap by $O(G(l)+b\ell^2)$. During motion this comparison holds at the specified time if \eqref{suffix} holds there.

Fix a deterministic time in the epoch. The union over both orientations contains at most six candidate indices. Hence the probability that the time is assigned to one of them is at most $6/J\le3h$, even when the orientation depends on the offset.
For each fixed offset, the relative time in the slot is deterministic. Conditionally on the starting history, Lemma~\ref{fixed} with $M_0=2L_0$ bounds the probability of still being in motion with $V_{t+1}>1$. For this test reset the record to zero on inactive rounds.
More explicitly, let $A$ be the event that the offset assigns a
candidate index in either orientation and the slot is used. It is
known at slot start. For any conditional bound $p_0$ on the endpoint
failure event $B$, we have $\Pr(A\cap B)\le p_0\Pr(A)$ by the
tower property. This uses no independence between the offset and
the oracle and no conditioning on the regular event or future motion. In a late epoch the additional failure probability is at most
\[
 3h\cdot16\epsilon(1+\log(2L_0))h^q<\delta/2,
 \qquad h^{q+1}=\delta .
\]
In an early epoch \eqref{suffix} already holds. The preceding epoch controls the initial gap because $b_{n/2}\le2b_n$. For $n=1$ use $G(0)\le1/2$.

Finally $b^{-q}=nh$, so $(1+6J)L_0$ lies between $n$ and $40n/\epsilon_n$.
At a time $T$ in epoch $n$, $T\le80n/\epsilon_n$ and $n\le2T$.
Replacing $n$ by $T$ costs only logarithms. In particular, with probability at least $1-\delta$,
\[
 G(x_{T+1})\lesssim\log^{2+1/q}(\ee T/\delta)
 \min\{T^{-\beta},\, T^{-1/q}\delta^{-1/(q(q+1))}\},
\]
since $T/n\le80\cdot10^{10}\ell_n$ and $\beta\le1/q$. Interpolating as in \eqref{uniform} gives $F/(q+1)$.
This completes the proof of Theorem~\ref{main}.

\section{Clipping schedules fixed before the run}\label{static}

We allow more freedom than the choice of a clipping radius and a step
size. Let $\phi_t:[0,\infty)\to[0,\infty)$ be nondecreasing with
$\phi_t(0)=0$ and $\phi_t(v)/v$ nonincreasing for $v>0$. Use
\[
 x_{t+1}=x_t-\phi_t(\norm{g_t})\,g_t/\norm{g_t}
\]
with zero movement at $g_t=0$. Clipping gives
$\phi_t(v)=\eta_t\min(v,\lambda_t)$. The entire sequence of responses
is chosen before the run from the parameters and an independent seed,
with joint measurability in the seed and the input. There is no
independence requirement across times. Risk averages over both the
seed and the observations.

\begin{theorem}\label{preset}
For $1<p\le2$ and $0\le r\le1/q$, the smallest admissible power
for preassigned schedules, both in each fixed dimension and uniformly
over dimensions, is
\[
 \begin{array}{ll}
 F & \text{if the schedule can use }\delta,\\[2pt]
 0 & \text{if it cannot and }r\le\beta,\\[2pt]
 F/((q+1)r-1) & \text{if it cannot and }\beta<r\le1/q .
 \end{array}
\]
Deterministic schedules attain these powers. Both lower bounds hold
for the larger class of preassigned responses above, even on the line
with i.i.d. additive noise.
\end{theorem}

Peng, Tang and Jia~\cite[Theorems 2 and 5]{ptj} gave both upper bounds
for each $r$. Sections~\ref{blocks}--\ref{potential} gave a single
schedule for all $r$ when $\delta$ is available. We prove the converse
for both models together, and give a short proof of the upper bound
without $\delta$ at the end of this section.

\subsection{Two noise laws and a common schedule}

The lower bound uses two kinds of error. A symmetric shock can separate
two trajectories for many rounds. A frequent small positive noise can
drive an iterate to the left. To make progress to the right in the
second experiment, the rule needs enough large responses to rare draws
to offset this drift. We normalize the required progress by the total
drift for each seed. This lets us treat unbounded random schedules
without imposing any moment condition on the parameters.

Suppose $\beta<r\le1/q$ and that \eqref{risk} holds with $c$ strictly
below the asserted power in the model under consideration. Let $N$ tend
to infinity through powers of two. We will test a distant minimizer at
loss scale $b=N^{-u}$ and test symmetric shocks at a possibly larger
scale $B=N^{-2v}$ with failure probability $\delta=N^{-z}$. We choose
positive $u,v,z$ so that
\begin{equation}\label{choicestatic}
 u<r,\qquad 1-qu<v\le u/2,\qquad
 1-qu+u-2v<z,\qquad 2v<r-zc .
\end{equation}
If the schedule uses $\delta$, take $z=1/(2q+1)$,
$\beta<u<r-zc$ and $2v=u$. Use $\delta$ for both experiments.
Otherwise we may test the distant minimizer at confidence $1-1/4$,
using exactly the same distribution of schedules as for the symmetric
shocks. At $u=r$, $v=1-qr$, the lower threshold on $z$ is
$(q+1)r-1>0$ and $r-2v=F$. Since $c((q+1)r-1)<F$, we may first
take $z$ just above this threshold, then set $u=r-\kappa$ and
$v=1-qr+(q+1)\kappa$ for sufficiently small $\kappa>0$.
This gives \eqref{choicestatic} even at $r=1/q$.

Set
\[
 m=8b,\qquad P=K m^q,\qquad A=2m/P,\qquad M=NP.
\]
We use i.i.d. additive noise throughout each experiment. The symmetric
law gives $+A$ and $-A$ with probability $P/2$ each and zero otherwise.
The skewed law gives $2m-A$ with probability $P$ and $2m$ otherwise.
Both means vanish. Their $p$th moments are at most
$(2m)^p+PA^p=(2m)^p+2^p K^{1-p}\le1$ for fixed sufficiently large
$K=K(p)$ and all large $N$. The useful consequences of \eqref{choicestatic}
are
\begin{equation}\label{smallrates}
 M\sqrt B\longrightarrow0,\qquad M\delta B/b\longrightarrow0
\end{equation}
at polynomial rates. The first limits progress from small movements,
and the second will limit the larger ones.

For a given seed define the response lengths and the normalization
\[
 w_i=\phi_i(m),\qquad d_i=\phi_i(A),\qquad
 W=1+\sum_{i=1}^N w_i .
\]
Run on $H_m(x-1)$ with the skewed noise. On an ordinary draw the
observation is at least $m$, so the iterate decreases by at least $w_i$.
On a rare draw its increase is at most $d_i$. Since $w_i\le d_i$,
\[
 x_{N+1}\le 1-W+2\sum_{i\ \mathrm{rare}}d_i .
\]
The risk bound at $N$ forces $x_{N+1}>1/2$ with probability at least
$3/4$ for large $N$, since the threshold is at most $b$ and
$H_m(1/2)>b$. Thus $\sum_{i\ \mathrm{rare}}\min(d_i/W,1)>1/4$
on success. The seed is independent of the rare draws. Consequently
\begin{equation}\label{demand}
 P\,\E\sum_{i=1}^N\min(d_i/W,1)\ge 3/16 .
\end{equation}

\subsection{How long a random sign remains visible}

Partition $1,\ldots,N$ into dyadic blocks $I=[n,2n)\cap[1,N]$,
$n=1,2,4,\ldots,N$, using integer endpoints. The indices in blocks
with $n<N^{1-2v}$ contribute at most $2MN^{-2v}=o(1)$ to
\eqref{demand}. On each remaining block set
\[
 B_n=B\sqrt{N/n},\qquad R=B_n/b\ge1,\qquad M_n=nP .
\]
Then $B_n\le N^{-v}$ and the risk threshold at every $t\in I$ with
failure probability $\delta$ is at most $B_n$ for large $N$, since
$r\le1/2$ and $2v<r-zc$. Also
\begin{equation}\label{uniformsmall}
 M_n\sqrt{B_n}\le M\sqrt B,\qquad M_n\delta R\le M\delta B/b .
\end{equation}

Use the symmetric noise on a centered objective $H_s$. A single
finite grid suffices even when $W$ has no finite mean. For each
$\rho=2^{-j}$, $0\le j\le\log_2 N$, set
\[
 L_*=16\sqrt{B_n},\qquad D=\max(L_*,\rho W),\qquad
 s=\frac{8B_n}{\max(L_*,\rho)},\qquad \gamma=s/m .
\]
The selection threshold $D$ may depend on the seed. The slope $s$ is deterministic, so all seeds face the same instance.
We have $D\ge\max(L_*,\rho)$ since $W\ge1$.
For large $N$ we have $L_*\le1$, $\gamma\ge1$, $s\le D/4$,
$s\le A/2$ and $H_s(D/4)\ge sD/8\ge B_n$.
The normalization gives
\[
 \rho^2 W\gamma/D=R\,\frac{\rho W}{D}
                         \frac{\rho}{\max(L_*,\rho)}\le R .
\]

Fix a seed. Select the indices $i\in I$ with $d_i\ge D$ and write
$K_D$ for their number. Split $I$ into at most
\[
 J_D=1+16W\gamma/D
\]
consecutive pieces so that in each piece the sum of $w_i$ after its
first index is at most $D/(16\gamma)$. Accumulate from the right,
closing a piece including the index that first takes the sum over this
threshold. Only the leftmost piece may have smaller total cost.

Consider the endpoint just after the $j$th selected draw of a piece.
The chance of at least one nonzero noise among these $j$ draws is
$1-(1-P)^j$. On this event pair outcomes by reversing the sign at the
first such draw and keeping every other noise fixed. The two observations
at that draw have opposite signs and magnitudes at least $A/2$.
Each movement has length at least $\phi_i(A/2)\ge d_i/2$, so the new
positions differ by at least $D$. At each subsequent draw $i$ the
observations differ by at most $2s$, since the noises are identical.
The loss of separation is at most
\[
 2\phi_i(2s)\le4\phi_i(s)\le4w_i\gamma.
\]
Indeed, for observations of opposite signs both magnitudes are at most
$2s$. For the same sign use subadditivity of $\phi_i$, which follows by
bounding $\phi_i(x)$ and $\phi_i(y)$ below by $x$ and $y$ times
$\phi_i(x+y)/(x+y)$ when $x+y>0$.
Thus the final separation is at least $3D/4$. One of the paired positions
has absolute value strictly above $D/4$. The pairing preserves probability
because the schedule is unchanged.

The conditional failure probability at this endpoint is at least
$[1-(1-P)^j]/2\ge Pj/[2(1+Pj)]$. A piece with $k$ selected draws
therefore contributes at least $Pk^2/[4(1+Pk)]$ to the expected number
of failures. Sum over pieces by Cauchy--Schwarz, then average over seeds.
The total over all deterministic times in $I$ bounds the selected
failures, giving
\begin{equation}\label{randomcount}
 n\delta\ge\frac14\E\frac{P K_D^2}{J_D+P K_D}.
\end{equation}
We used no risk guarantee conditional on the seed.

\subsection{Summing the normalized responses}

Let $X_\rho=P\rho\,\E K_D$. By Cauchy--Schwarz in \eqref{randomcount},
\[
 X_\rho^2\le4M_n\delta\,\E[\rho^2(J_D+P K_D)]
 \le4M_n\delta(17R+X_\rho).
\]
Thus $X_\rho\lesssim\sqrt{M_n\delta R}+M_n\delta$.
If $d_i\ge L_*$ and $y=\min(d_i/W,1)\ge1/N$, the grid contains
$\rho\in(y/2,y]$ and $i$ is selected at this level. All other indices
have $y\le L_*+1/N$. Consequently
\[
 P\E\sum_{i\in I}\min(d_i/W,1)
 \le M_n(L_*+1/N)+2\sum_\rho X_\rho .
\]
There are $O(\log N)$ blocks and as many levels per block.
The polynomial slack in \eqref{smallrates} and \eqref{uniformsmall},
together with $P=O(N^{-qu})$, makes the total tend to zero,
contradicting \eqref{demand}. Embedding the line in a coordinate axis
proves both lower bounds in every dimension.

\subsection{The matching schedule without a confidence input}\label{noconfup}

We give a variant of the argument of Peng, Tang and Jia~\cite[Appendix J]{ptj}.
We interpolate a concentration bound based on a deterministic cap
on each weighted squared error with a first-moment bound on their sum.
It suffices to treat $\beta\le r\le1/q$, using $r=\beta$ for slower
rates. In each dyadic block $[n,2n)$, $n=2^j$, use
\[
 b_n=n^{-r},\quad h_n=n^{qr-1},\quad
 \epsilon_j=10^{-10}(1+j)^{-2},\quad
 \eta_i=\epsilon_j/(nb_n),\quad \lambda_i=4b_n^{1-q}.
\]
Thus $\eta_i\lambda_i=4\epsilon_j h_n$ and the rule uses no $\delta$.

\paragraph{A radius estimate.}
Write $\mu_i=\nabla f(x_i)$, $a(g)=\min(1,\lambda_i/\norm g)$
with $a(0)=1$, and $C_i=A_i\mu_i+d_i$ with
$A_i=\E_{i-1}a(g_i)$. Globally,
\[
 \norm{\E_{i-1}d_i}\le b_n,\qquad
 \E_{i-1}\norm{d_i}^2\le 10b_n^{2-q},\qquad \norm{d_i}\le3\lambda_i .
\]
Indeed $a$ is $1/\lambda_i$-Lipschitz. Subtract $a(\mu_i)$ in the
expectation of $a(g_i)(g_i-\mu_i)$ and use
$\min(1,t)\le t^{p-1}$ to bound the bias by $\lambda_i^{1-p}$.
For the conditional variance compare $C_i$ to $\clip(\mu_i,\lambda_i)$.
Their distance is at most $\min(\norm{g_i-\mu_i},2\lambda_i)$.
The range bound follows by centering $C_i$ and adding the bias.

Put $R=100\log(10/\delta)$. Until the first exit from radius $R$,
including the step causing it, the increase in squared distance is at most
\[
 R Y_i+Z_i,\quad Y_i=2\eta_i\ip{d_i}{x^\star-x_i}/R,
 \quad Z_i=2\eta_i^2\norm{d_i}^2.
\]
Here $\norm{\mu_i}^2\le2G(x_i)$ and $2\eta_i A_i\le1$ absorb the
gradient terms as in the squared-distance expansion.
Set both variables to zero after the exit. They have absolute value at
most one, and
\[
 \sum_i(|\bar Y_i|+\overline{Y_i^2}+\bar Z_i)
 \le\sum_{j\ge0}(2\epsilon_j+60\epsilon_j^2 h_{2^j})<1 .
\]
Apply the second and first tests in \eqref{tests} respectively, maximally
over prefixes with $K=1$, $u=\log(10/\delta)$. Outside probability
$\delta/5$, the squared distance stays below
$1+R(1+u)+2+u<R^2$.

\paragraph{The last two blocks.}
Let $n\le T<2n$, $n\ge2$, $\tau=n/2$ and abbreviate $b=b_n$, $h=h_n$,
$L=\log(10T/\delta)$. If $\lambda_\tau<2R$, then $b^{-1}\lesssim R$
because $q\ge2$, and the radius bound gives $G(x_{T+1})\lesssim bL^3$.
Otherwise, whenever the queries through $i$ are inside the radius,
$e_i=C_i-\mu_i$ satisfies
$\norm{\E_{i-1}e_i}\le2b$ and
$\E_{i-1}\norm{e_i}^2\le 8 b_{n'}^{2-q}$ on the block with index $n'$,
by the proof of \eqref{clip} with $\norm{\mu_i}\le\lambda_i/2$.

Take $U_i=1+S_i$ in the window proof. These weights are deterministic.
With $J_i$ the predictable indicator of no exit through query $i$, put
\[
 Q=\sum_{i=\tau}^T J_i\eta_i^2
      (\norm{e_i}^2+\E_{i-1}\norm{e_i}^2)/U_i .
\]
We have $\E Q\lesssim hbL$ since
$\eta_i b_{n'}^{2-q}=\epsilon_{\log_2 n'}h_{n'}b_{n'}\le4hb$ and
$\sum_i\eta_i/U_i\le\log U_\tau\le 2L$.
The same bound holds pathwise for the predictable sum in $Q$.
The realized summands are bounded by a constant times $h^2$ since
$h_{n/2}\le2h$. The first test in \eqref{tests} and Markov's inequality
give, outside probability $2\delta/5$,
\[
 Q\lesssim L\min(h^2,hb/\delta)
   = bL\min(n^F,n^{qr-1}/\delta)
   \le bL\delta^{-c_0}.
\]
Here $h^2\ge b$, $c_0=F/(F+1-qr)=F/((q+1)r-1)$, and the last
inequality takes weight $c_0$ on the second term.

Choose a deterministic upper bound $K=C bL\delta^{-c_0}$ for $Q$ on
this event, with $C\ge1$. Repeat the potential argument with comparator
$x^\star$ and $\rho=1/(8K)$ in the third test of \eqref{tests}, using
$u=L$ on all prefixes. For this test multiply $Y_i$ from
Section~\ref{potential} by $J_i$. The failure cost is at most $T\ee^{-L}$.
Pull the predictable factor $J_i\eta_i(y_i-x_i)/U_i$ outside the
conditional second moment before using $\norm{y_i-x_i}^2\le2MU_i$,
where $M$ is the peak potential. Thus on each prefix
$\sum(Y_i^2+\overline{Y_i^2})\le2MQ$ for the stopped variables.
On the intersection of the good events all $J_i=1$ and the weighted bias is at most
$4b\sqrt{S_\tau}\lesssim\sqrt b$. Thus the conditional means contribute
$O(\sqrt{Mb})\le M/4+O(b)$ and the
square term costs at most $2\rho M Q\le M/4$. We obtain
\[
 G(x_{T+1})\lesssim R^2/(1+S_\tau)+KL
 \lesssim b\delta^{-c_0}L^4,
\]
using $\epsilon_j/(2b)\le S_\tau\le2/b$ with $j=\log_2 n$. For $r>\beta$, the factor
$R^2$ in the first term can be absorbed into a constant depending on
$p,r$ times $\delta^{-c_0}$, giving a logarithmic power of two.
The same observation applies to $R^3$ in the early case.
The case $T=1$ follows directly
from the radius bound. This completes Theorem~\ref{preset}.

\section{Adaptation without knowing the confidence level}\label{blind}

A related question in Agrawal~\cite[Section~6]{ag} is whether an
adaptive rule can attain $F/q$ without knowing $\delta$. There is
a strict obstruction even on the line. The key is that the same rule
must make progress at one confidence level and limit overshoots at
another.

\begin{theorem}\label{noinput}
Suppose $\beta<r\le1/q$ and a scalar rule independent of $\delta$
satisfies \eqref{risk}. Then
\[
 c\ge \frac{F}{1-q+q^2r}\quad\text{on the line},\qquad
 c\ge \frac{F}{q((q+1)r-1)}\quad\text{uniformly over dimensions}.
\]
More generally, in any fixed dimension $d$, if $c<r$ then
\begin{equation}\label{freefinite}
 1-qr\ \ge\ \frac{r-c}{2-qc}
     \sum_{i=0}^{d-1}\left(\frac{c}{2-qc}\right)^i .
\end{equation}
\end{theorem}

\begin{proof}
Write $a=1-qr$, so $F=r-2a>0$. Use $d=k+1$ and choose
\[
 0<v_k\le\cdots\le v_0<u<r,\qquad 1-qu<v_0,\qquad v_{k+1}=0.
\]
Suppose for each $0\le j\le k$ there is a $z_j>0$ with
\begin{equation}\label{levelconf}
 z_j>1-qv_j-v_{j+1},\qquad 2v_j<r-cz_j .
\end{equation}
We show that this is impossible. In the coupled construction of
Section~\ref{lower} use horizontal scale $b=N^{-u}$ and set
$D_j=s_j=N^{-v_j}$ for $0\le j\le k$. Keep the probabilities
$P=K(8b)^q$ and $Q_j=K s_j^q$. The same global moment calculation
applies. At time $N$, risk with $\delta=1/4$ gives
$\E M_N\ge3/8$ for large $N$.

For layer $j$, test loss against $s_j^2 w_t$ at confidence input
$\delta_j=N^{-z_j}$ in the bound only. The rule is unchanged.
By \eqref{levelconf} and $r\le1/2$ the marginal failure probability
is at most $\delta_j$ for all $t\le N$ on every instance.
Two good endpoints still give the allowance $\min(1,4D_jw_t)$, and
a final crossing beyond this allowance gives translated loss greater
than $s_k^2w_t$ since $8b=o(s_k)$. Repeating \eqref{entries}--\eqref{layers}
and the final integration with these layer-specific thresholds gives,
with $D_{k+1}=1$,
\[
 \frac38\le C_{p,d}\left(NPD_0+
   \sum_{j=0}^k\delta_j(1+N Q_j D_{j+1})\right).
\]
Here $P\le Q_j$ for large $N$. Every term tends to zero.

It remains to choose the scales. Suppose $c<r$ and
\eqref{freefinite} fails. Set $\theta=c/(2-qc)<1$ and
$S_j=\sum_{i=0}^{d-j-1}\theta^i$ for $0\le j\le d$, so $S_d=0$.
Choose $v_0$ just above $a$ with
$v_0<(r-c)S_0/(2-qc)$, $v_0<r$ and $(q+1)v_0<1$.
Put $v_j=v_0 S_j/S_0$. These powers are nonincreasing and
\[
 (2-qc)v_j-cv_{j+1}=(2-qc)v_0/S_0<r-c\qquad (j<d).
\]
Thus we can choose each $z_j$ just above $1-qv_j-v_{j+1}>0$
and $u$ just below $r$, giving the contradiction above.

For $d=1$, \eqref{freefinite} gives $c(1-qa)\ge F$.
For a uniform power we can take $d\to\infty$ in the necessary
inequality, giving $c(1-(q+1)a)\ge F$.
Both conclusions also hold if $c\ge r$, since $r\le1/q$.
\end{proof}

The right side of \eqref{freefinite} equals
$(r-c)(1-\theta^d)/(2-(q+1)c)$, with $\theta=c/(2-qc)$.
It decreases strictly from $r/2>1-qr$ to zero as $c$ runs from zero to
$r$, since $(q+1)r<2$. The root at equality gives a lower
bound that converges monotonically to the uniform one as $d$ grows.
Both the line and uniform lower bounds exceed $F/q$. At $r=1/q$ they give $c\ge1/q$,
while Theorem~\ref{preset} gives $c=1$ for the best preassigned
schedule without $\delta$. Section~\ref{multi} attains both lower
bounds. The intermediate fixed dimensions retain a gap for
$\beta<r<1/q$.

\subsection{How fast must a rule be able to recover?}

The schedule in Section~\ref{noconfup} uses step sizes of order
$t^{r-1}$ up to logarithms. We now allow adaptation, keeping only
an upper bound on the steps taken on small observations. Suppose
there are deterministic bounds $A_t\ge0$ independent of the instance
and seed. We require, on every history and for every $N\ge1$,
\begin{equation}\label{envelope}
 0<\norm{g_t}\le1\ \Longrightarrow\ c_t\le A_t,\qquad
 \sum_{t=1}^N A_t\le C' N^r\log^\kappa(\ee N)
\end{equation}
for some finite $C',\kappa\ge0$. There is no restriction on the
response to larger observations. The sum is over deterministic
upper bounds, so a bound on the steps spent on the realized path
alone would be weaker.

\begin{theorem}\label{limited}
Let $\beta<r\le1/q$. Without a confidence input, under
\eqref{envelope} the optimal power is
\[
 \frac{F}{r}\quad\text{on the line},\qquad
 \frac{F}{(q+1)r-1}\quad\text{in every dimension }d\ge2
     \text{ and uniformly over dimensions}.
\]
In particular, both powers equal one at the statistical rate.
\end{theorem}

Any fixed positive cutoff can replace one in \eqref{envelope}.
Indeed the lower bounds use the restriction only on observations
of size at most $2s$ with $s\to0$, and the upper bounds impose it
at all sizes. For $0<r\le\beta$ the optimal power remains zero.
Use the schedule of Section~\ref{noconfup} with this $r$.
The radius and predictable-sum estimates there are unchanged.
Now $h^2\le b$ and $hb\le b$, so the first test alone gives
$Q\lesssim bL$ outside probability $\delta/5$. The rest of the
argument uses $c_0=0$. At $r=0$ one can stay at the origin.

The extra coordinate allows us to charge the \emph{length} of a
transverse excursion to its recovery cost. On the line we can charge
only the crossing of each fixed target. Randomizing the time of a
crossing and tapering the steps within each slot attains this lower
cost.

\paragraph{Lower bounds.}
Set $a_0=1-qr$ and suppose the power is strictly below the claimed
value. Take $z$ just above $r$ on the line and just above $r-a_0$
in dimension two. In both cases $r-cz>2a_0$ and $z>a_0$.
Choose $v$ just above $a_0$ and $u$ just below $r$ so that
\[
 0<1-qu<v<\min(z,u),\qquad 2v<r-cz.
\]
Put $b=N^{-u}$, $m=8b$, $s=N^{-v}$, $P=K m^q$ and
$\delta=N^{-z}$. Use the weights $w_t$ and the running progress
$M_t,L_t$ of Section~\ref{lower}. Far success at confidence $3/4$
gives $\E M_N\ge3/8$. At every $t\le N$ the probability of loss above
$s^2w_t$ is at most $\delta$ by \eqref{risk}. Indeed $r\le1/2$
and the exponent inequality is strict.

First take $H_m(X-1)+H_s(Y)$ in the plane. On a progress draw of
probability $P$, return $(H'_m(X-1),\xi m)/P$ with a fresh fair sign.
Otherwise return $(0,H'_s(Y)/(1-P))$. This oracle is unbiased.
Its raw moment is at most $2^{p/2}K^{1-p}+s^p(1-P)^{1-p}$, so the
central moment condition holds for large $K$ and then large $N$.
Write $[x]_0^1=\max(0,\min(1,x))$ and track the excess distance
\[
 U_t=[\,|Y_{t+1}|-2s w_t\,]_0^1,\qquad U_0=0.
\]
Call an endpoint bad if its transverse loss exceeds $s^2w_t$.
Then $U_t>0$ implies a bad endpoint. On a progress draw following a
good endpoint, $|Y_t|\le(3/2)s w_{t-1}$ for $t>1$, and $Y_1=0$.
Since $L_t\le|Y_{t+1}-Y_t|$ and $L_t\le1/2$,
\[
 L_t\le U_t-U_{t-1}+5s w_t.
\]
Following a bad endpoint, adding two to the right side suffices.
Off the progress draws $L_t=0$, and $U_t$ can decrease only from a
bad endpoint, by at most $2s A_t$ since the observation has norm
at most $2s\le1$ and the threshold decreases. Telescoping gives
\[
 \E M_N\le\delta+10NPs+2NP\delta+2s\delta\sum_{t\le N}A_t=o(1).
\]
Here the progress draw is fresh and $r-v-z<0$. This proves the
lower bound in dimension two, hence in all higher dimensions.

On the line use $H_m(X-1)$ and the translated objectives of
Section~\ref{lower} with translation $y\in[0,1/2]$ and positive
slope cap $s$. For either derivative $l$ return $l_+$ on every
draw, adding $l_-/P$ with probability $P$. The raw moment is at
most $s^p+K^{1-p}$ for large $N$. Couple the two processes through
the first crossing as before. On the translated path $X^y$ put
\[
 U_t^y=\left[\frac{X^y_{t+1}-y-m}{s w_t}-2\right]_0^1,\qquad U_0^y=0 .
\]
Positivity implies translated loss above $s^2 w_t$. A decrease
requires a positive preceding value and is at most $A_t$, since
a leftward move uses an observation of size at most $s$.
For $y\in(M_{t-1}, M_t-4s w_t)$ on the far path, the first crossing
raises $U^y$ from zero to one, as $m\le s$. For each fixed $y$ the
expected number of such crossings is bounded by the expected total
positive variation, at most $\delta(1+\sum_{t\le N} A_t)$ by telescoping.
Integrating the far-path intervals and charging the other progress
to the rare draws gives
\[
 \E M_N\le 8NPs+\tfrac12\delta\left(1+\sum_{t\le N}A_t\right)=o(1)
\]
since $z>r$. This proves the line lower bound.

The lower bounds extend to a moment assumption on the scalar
coefficients. For $v'>1$, replace \eqref{envelope} by
\[
 \sum_{t\le N}\big\|c_t\ind_{\{0<\norm{g_t}\le1\}}\big\|_{L^{v'}}
 \le C'N^r\log^\kappa(\ee N)
\]
uniformly over instances. Each lower bound of Theorem~\ref{limited}
then holds multiplied by $1-1/v'$. Indeed, H\"older's inequality
on the preceding bad event replaces $\delta\sum A_t$ in each
recovery term by $\delta^{1-1/v'}$ times the displayed sum.
Take $z$ just above $r/(1-1/v')$ on the line and
$(r-a_0)/(1-1/v')$ in the plane. Under the strict contrary inequality
we still have $r-cz>2a_0$, so choose $v$ near $a_0$ and $u$ near $r$
as before.

\paragraph{Matching schedules.}
The upper bound of Section~\ref{noconfup} satisfies \eqref{envelope}
since its step sizes sum to at most $n^r$ on a dyadic block.
For the line, put $\chi=F/r\in(0,1]$ and use the epochs and slots of
Section~\ref{line} with
\[
 b=n^{-r},\quad h=n^{qr-1},\quad
 \ell=100(1+2r/\chi)\log(10n),\qquad \epsilon=10^{-10}/\ell .
\]
Keep the tests, decisions and lengths $L_0=\lceil b^{-q}/\epsilon\rceil$,
$J=\lceil2/h\rceil$. In each used slot take exactly $2L_0$ projected
steps, then test as before. With $k$ motion steps remaining, including
the current step, use
\[
 \eta_i=a\,k/(2L_0),\qquad a=\epsilon h b^{q-1},\qquad
 \lambda_i=4b^{1-q}.
\]
No record is needed. We have $h/b\le L_0 a\le2h/b$ and
$h/b\le\sum_{\rm motion}\eta_i\le4h/b$.
Projection only shortens a step. Even if all slots are used, the
deterministic envelope $a$ over the epoch costs at most $40 n^r$,
since the epoch lasts between $n$ and $40n/\epsilon$ rounds and
$a=\epsilon n^{r-1}$. Summing over epochs proves \eqref{envelope}.

We detail why tapering allows an accurate end to every slot.
On any deterministic motion subwindow use $U_i=1+S_i$ and $Q$ from
Section~\ref{noconfup} with $J_i=1$. The comparator is the initial
point of the subwindow or the projection of $x^\star$ onto the slot.
All estimates are conditional on the starting history. The predictable
square sum and $\E Q$ are $O(hb\ell)$ by \eqref{clip},
$\eta_i b^{2-q}\le\epsilon hb$ and $\sum\eta_i/U_i\le\log U_{\rm start}$.
Each realized summand is $O(h^2)$. If the window ends with the motion,
then $U_i\ge a k^2/(4L_0)$, giving the sharper bound
\[
 \eta_i^2\lambda_i^2/U_i\le a\lambda_i^2/L_0\le16\epsilon^2hb .
\]
Here $\norm{e_i}\le2\lambda_i$. By the first test in \eqref{tests}
the whole sum is at most $K=C hb\ell$ at motion end except with
probability $\ee^{-\ell}$, for a sufficiently large absolute $C$.

Fix a deterministic $K\ge hb$ before testing. On paths with $Q\le K$,
the potential argument of Section~\ref{noconfup} with $\rho=1/(8K)$ gives
\begin{equation}\label{taper}
 G(x_{\rm end})\lesssim G(z)+
 \frac{|x_{\rm start}-z|^2}{1+S_{\rm start}}+K\ell
\end{equation}
outside one additional test of cost $\ee^{-\ell}$ per prefix.
Indeed the weighted bias is at most $2b\sqrt{S_{\rm start}}\le4\sqrt{hb}$,
and the sum of both square terms is at most $2MQ$. The signed test
\eqref{signed} holds with $H=0$ since $\sum\eta_i\le4h/b$ and
\eqref{cost} holds for $\eta_i\le a$ on base steps. The proof of
Section~\ref{line} for lag and termination thus gives $O(b\ell^2)$
loss at epoch end. It uses \eqref{taper} for every suffix to motion
end and $|x_{\rm start}-z|\le2h$ for the full motion.
For each fixed $(T,\delta)$ include also the exponential tests below
on motion prefixes. Only two values of $K$ are needed, one for motion
ends and one for the specified prefix. The preceding epoch needs
only its terminal guarantee. Counting as in Section~\ref{line}, the total
failure probability of all exponential tests in epoch $n$ is at most
$10^4 J(2L_0+2)^4\ee^{-\ell}\le n^{-2r/\chi}/100$.
Here $J\le3n$ and $L_0\le2n/\epsilon$.

For the specified time it suffices to consider $\delta\ge n^{-r/\chi}$,
since otherwise $b\delta^{-\chi}\ge1$ and the loss is at most two.
For large $n$, regularity of this epoch and the preceding one costs
at most $(1+2^{2r/\chi})n^{-2r/\chi}/100\le\delta/2$. The only remaining risk is inside the motion of
a candidate slot. Its assignment costs at most $3h$ in probability.
If $\delta\ge12h$, discard this event. Otherwise put
$\zeta=\delta/(12h)$. For the prefix through the specified step use
the first test and Markov's inequality as in Section~\ref{noconfup}.
Conditionally at the slot start we can take
\[
 K=C\ell\min(h^2,hb/\zeta)
 \lesssim \ell h^2\min(1,b/\delta)
 \le \ell b\delta^{-\chi},
\]
since $h^2=b^{1-\chi}$. Only the proof uses $\zeta$ and $K$. The Markov failure probability $\zeta$ costs
at most $3h\zeta=\delta/4$ after summing over offsets. The exponential
tests fit the same epoch count, including all prefixes. As in
Section~\ref{line}, no conditioning on epoch regularity is needed.
Apply \eqref{taper} with the entering point as comparator. Its gap is
bounded by the initial gap of the epoch. This gives $O(b\ell^2\delta^{-\chi})$
at the specified time. Finally $n\le2T$ and $T\le80n/\epsilon$,
so the logarithmic power $2+r$ suffices. The finitely many small
epochs are covered by enlarging the constant depending on $p,r$.
This proves Theorem~\ref{limited}.

\section{Sharp adaptive powers without a confidence input}\label{multi}

A single recovery scale is tuned to a single failure probability.
Instead, charge the same squared displacement to several records,
one for each loss level $u$ between $b$ and $h^2$. A step that damages
the guarantee at a high level calls for fast recovery. As the damage
subsides the rule can afford to clip less and take smaller steps.

\begin{theorem}\label{attainblind}
For $\beta<r\le1/q$, among scalar rules without a confidence input,
the smallest admissible powers in \eqref{risk} are
\[
 c_{\rm unif}=\frac{F}{q((q+1)r-1)}
 \quad\text{uniformly over dimensions},\qquad
 c_{\rm line}=\frac{F}{1-q+q^2r}
 \quad\text{on the line}.
\]
The dimension-uniform rule uses predictable step sizes and radii.
At $r=1/q$ the optimum is $1/q$ in every positive dimension.
\end{theorem}

Theorem~\ref{noinput} gives the lower bounds. We prove attainment.
Throughout this section constants may depend on $p,r$. At dyadic
index $n$ write
\[
 b=n^{-r},\qquad h=n^{qr-1},\qquad L=\log(\ee n),\qquad
 \epsilon=10^{-10}L^{-6},\qquad a=\epsilon h b^{q-1}.
\]
Thus $na=\epsilon/b$ and $b\le h^2\le1$. For each fixed $A>0$
and each deterministic time in the block or epoch, we will bound
the loss in general dimension and on the line, respectively, by
powers of $L$ times
\[
 b+\min\{h^2,hb\,\delta^{-1/q}\},\qquad
 b+\min\{h^2,hb\,(h/\delta)^{1/q}\}.
\]
Each bound has failure probability at most $\delta/4+O(n^{-A})$.
For very small $\delta$ we use a separate deterministic estimate.
The extra $h$ in the second bound comes from the random location
of the crossing slot.

\subsection{Choosing a recovery level}

Use the grid $\mathcal U=\{b\,2^{j/q}:j\in\mathbb Z_{\ge0},\ b\,2^{j/q}\le h^2\}$
of size $m\lesssim L$. Set
\[
 D(v)=\epsilon h^{2-q}v^{q-1},\qquad
 d(v)=vD(v).
\]
Successive $d(v)$ double. We have $a\le D(b)$ and $D(v)\le\epsilon v$.
Start with $V_1(u)=0$ for all grid levels, using local indices. Before
each draw choose a step $\eta$ and a clipping scale $z$ as follows.
\begin{enumerate}
\item If some $V_i(v)\ge d(v)$, use the largest such $v$ and set
      $\eta=2D(v)$, $z=v/h$. Call this full recovery at $v$.
\item Otherwise, if $V_i(b)\ge ba$, use partial recovery at $v=b$,
      with $\eta=V_i(b)/b$ and $z=b/h$.
\item In all other cases use the base step $\eta=a$, $z=b$.
\end{enumerate}
Define the charge $P_i=v\eta_i$ in recovery and $P_i=0$ at base.
Clip at $\lambda_i=4L^{3/2} z_i^{1-q}$. Make the usual proposal and
use its full cost even under interval projection:
\begin{equation}\label{many}
 W_i=\eta_i^2\norm{\clip(g_i,\lambda_i)}^2,\qquad
 V_{i+1}(u)=[V_i(u)+W_i-u\eta_i]_+.
\end{equation}
On active steps $a\le\eta_i\le2\epsilon$ and
$\eta_i\lambda_i\le8\epsilon L^{3/2} h$. The unprojected rule resets
the records at each dyadic boundary. It takes zero steps for the
rest of a block if the next charge would bring the block total above
$\epsilon h$. On the line we reset at the start of each motion and
use no cap. All these decisions precede the draw. Maintaining the records takes
$O(\log(\ee n))$ scalars and as many operations per draw in addition
to the vector update, counting evaluations of real powers at unit cost.

Two features of \eqref{many} make the choice of scale useful.
The records are nonincreasing in their level. In recovery at $v$,
the deduction $\min(V_i(v),v\eta_i)$ from that record before adding
$W_i$ is at least $P_i/2$. Hence on every motion interval $I$,
\begin{equation}\label{charge}
 \sum_I P_i\le 2m\left(V_{\rm start}(b)+\sum_I W_i\right).
\end{equation}
On a prefix the same bound includes the \emph{next} proposed charge
without including its cost, by applying the deduction before that draw.
Second, unless there is full recovery at some $v\ge u$, all records
at $w\ge u$ satisfy $V_{i+1}(w)\le W_i$. For a base or partial step
this follows from $V_i(b)\le b\eta_i$. For full recovery at $v<u$,
the next grid point $v'$ satisfies
$V_i(w)\le V_i(v')<d(v')=2d(v)\le w\eta_i$.
This is the reason for the factor two in the step size.

\subsection{The probability of fast recovery}\label{fastproof}

Consider at most $M$ rounds with $\log(\ee M)\lesssim L$.
All estimates here can be conditional on the starting history.
In the analysis one may end motion predictably, setting costs and
charges to zero and clearing all records on subsequent inactive
updates. Retain the record just after the last active draw. We use
this convention also to stop before the first query with
$\norm{\nabla f(x_i)}>C_* L$ for a fixed constant $C_*$.
For sufficiently large $n$, the clipping radius is then at least
twice the gradient norm on active rounds. The proof of \eqref{clip}
gives bias at most $z_i$ and conditional second moments of both the
clipped observation and its error at most $C L^2 z_i^{2-q}$.
Indeed, $\E_{i-1}\norm{e_i}^2\le(2\lambda_i)^{2-p}
\le 8 L^{3/2}z_i^{2-q}$ by nonexpansiveness.
Use $\norm{\clip(g_i,\lambda_i)}^2\le
2\norm{e_i}^2+2\norm{\nabla f(x_i)}^2$ for the observation.
Consequently
\begin{equation}\label{feedback}
 \E_{i-1} W_i\le C L^2\epsilon
     (hb a\,\ind_{\{\text{base}\}}+P_i),
\end{equation}
since $\eta_i z_i^{2-q}\le2\epsilon v$ in recovery.
Write $B_*=\max_{i\le M}\E W_i$ under the starting law.

Fix $u\in\mathcal U$. Let $E_i$ mean that the current records qualify
for full recovery at a level at least $u$, even if motion is about to
end. Put $Z_i=\sum_{w\ge u}V_i(w)$ over the grid.
On $E_i^c$ we have $Z_{i+1}\le mW_i$. On $E_i$,
\[
 \E_{i-1} Z_{i+1}\le Z_i-d(u)/2 .
\]
Indeed on an active step the deduction is at least $P_i/2\ge d(u)$,
whereas $m\E_{i-1}W_i\le P_i/4$ for large $n$. Clearing the records
also suffices, since $Z_i\ge d(u)$ on $E_i$.

For $1\le s\le t\le M$ consider the event
$E_s^c\cap E_{s+1}\cap\cdots\cap E_{t+1}$. Starting with
$\ind_{E_s^c}Z_{s+1}$, kill the process as soon as a subsequent
$E_i$ fails. Its initial expectation is at most $mB_*$. There are
$t-s$ further deductions of at least $d(u)/2$ in conditional
expectation while alive, and on survival the terminal value is at
least $d(u)$. More precisely, with
$A_i=E_s^c\cap\bigcap_{l=s+1}^i E_l$, iteration gives
\[
 d(u)\Pr(A_{t+1})+\tfrac12 d(u)\sum_{i=s+1}^t\Pr(A_i)
 \le m B_* .
\]
The events are nested, so the survival probability is at most
$mB_*/[(1+(t-s)/2)d(u)]$. Summing over the last such $s$ is valid
since $E_1$ is false. We obtain
\[
 \Pr(E_{t+1})\lesssim m L B_*/d(u).
\]
Summing $2d(v)\Pr(E_i)$ with the event taken at $u=v$ over the grid
bounds the expected full charge by $O(m^2 L B_*)$. A partial charge
is at most $d(b)$ if the preceding round was full, and at most
$W_{i-1}$ otherwise. Applying the same bound at $b$ gives
$\E P_i\lesssim m^2 L B_*$, including the zero initial charge.
Substitution into \eqref{feedback} now closes the estimate:
\[
 B_*\lesssim L^2\epsilon^2 h^2 b^q+
                 L^2\epsilon m^2 L B_* .
\]
The last coefficient is $O(L^{-1})$, so
$B_*\lesssim L^2\epsilon^2h^2b^q$. Now $d(u)=\epsilon h^{2-q}u^q\le u$.
The event $V_{t+1}(u)>u$ implies $E_{t+1}$, giving at each
deterministic endpoint
\begin{equation}\label{manytail}
 \Pr\{V_{t+1}(u)>u\}\le
 C mL^3\epsilon (hb/u)^q\le (hb/u)^q
\end{equation}
where the final bound holds for all sufficiently large $n$ because
$m L^3\epsilon=O(L^{-2})$. The estimate uses the original conditional
law throughout.

\subsection{Control on intervals}

Fix a large constant $A$ depending only on $p,r$. We will spend
$O(n^{-A})$ probability on all exponential tests in a block or epoch.
Use test parameter $A'L$ for a sufficiently large constant $A'$.
The number of intervals, comparators, grid points and prefixes used
below is polynomial in $n$, since even on the line the epoch length
is $O(n/\epsilon)$. Increase $A'$ to cover the union bound.
For the stopped process above, \eqref{tests}, \eqref{feedback} and
the movement bound imply on all active intervals $I$, with
$S=\sum_I\eta_i$,
\begin{equation}\label{manyinterval}
 \sum_I W_i\lesssim L^2\epsilon
 \left(hb\sum_{I,\mathrm{base}}a+\sum_I P_i\right)
 +L^4\epsilon^2 h^2 .
\end{equation}
In the unprojected block the base sum is at most $\epsilon/b$.
Thus \eqref{charge} on prefixes, including the next charge, gives
$\sum P_i\lesssim m L^4\epsilon^2 h=o(\epsilon h)$ after absorption.
The cap cannot interrupt such a block. On the line the base sum
in one motion is at most $4h/b$, so the corresponding estimate is
$\sum P_i\lesssim m L^4\epsilon h^2=o(h^2)$.

In either case all records are $O(L^4\epsilon^2h^2)$.
Indeed let $V_{\max}$ be the largest value of the bottom record
on the active prefix. Unroll it as in Section~\ref{blocks}.
On every interval, substitution of \eqref{charge} into
\eqref{manyinterval} gives
\[
 \sum_I W_i\lesssim L^2\epsilon(hb S+mV_{\max})
                         +L^4\epsilon^2h^2 .
\]
Subtract $b S$ and maximize over intervals. The coefficient of
$V_{\max}$ tends to zero, proving the assertion. In particular
the scale $u=h^2$ is always available on this event: define its
record by \eqref{many} even if it lies above the grid.

\paragraph{A window ending at an accurate record.}
Suppose $V_{\rm end}(u)\le u$ for a level $b\le u\le h^2$.
For every suffix ending there,
\[
 V_{\rm start}(u)+\sum W_i\le u(1+S),\qquad
 \sum P_i\le u S+2m u(1+S).
\]
The second estimate charges levels below $u$ directly and sums
deductions at levels at least $u$, whose initial records are at most
$V_{\rm start}(u)$. On the other hand, \eqref{charge} and the bound
on $V_{\max}$ give
$\sum P_i\lesssim m(L^2\epsilon hb S+L^4\epsilon^2h^2)$.
Taking the smaller bound on the remainder after the term linear in
$S$, and using $\min(x,y)\le\sqrt{xy}$, gives
\begin{equation}\label{manybias}
 \sum\eta_i\norm{\E_{i-1} e_i}
 \le b S+h^{-1}\sum P_i
 \lesssim b S+\sqrt{u(1+S)} .
\end{equation}
Indeed, the two bounds give
\[
 h^{-1}\sum P_i\lesssim m L^2\epsilon bS+
 m h^{-1}\min\{u(1+S),L^4\epsilon^2 h^2\},
\]
and $m L^2\epsilon$ is bounded. For $R_i$ of
Section~\ref{potential}, we also have $\sum R_i\lesssim u(1+S)$.
In fact $R_i\le 2W_i+C L^2\epsilon(hba\,\ind_{\{\text{base}\}}+P_i)$
by \eqref{feedback}'s second-moment calculation and
$\eta_i^2\le 2\epsilon P_i$ in recovery, $a^2\le\epsilon hba$ at base.

These bounds add over a window in one motion or in two adjacent
unprojected blocks, using the larger $b,u$ and comparable $L$.
Assume $S_{\rm start}\lesssim1/b$. Repeat the deterministic grid
and potential proof of Lemma~\ref{compare}. Summation by parts
as in \eqref{parts} gives
\[
 \sum R_i/U_i\lesssim uL,\qquad
 \sum\eta_i\norm{\E_{i-1} e_i}/\sqrt{U_i}
       \lesssim b\sqrt{S_{\rm start}}+\sqrt u\,L
       \lesssim\sqrt u\,L .
\]
For clarity, the square-root term in \eqref{manybias} uses
$1+S_i\le U_i$ and the sum of relative weight increments is
$O(L)$. Use $\rho=1/(C uL)$ for a sufficiently large deterministic
$C$ in the third test. With peak potential $M'$ the mean term
is $O(\sqrt{M'u}\,L)$ and the quadratic penalty is at most $M'/4$.
The test price is $O(uL^2)$. Absorbing as before yields
\begin{equation}\label{manywindow}
 G(x_{\rm end})\lesssim G(z)+
 \frac{\norm{x_{\rm start}-z}^2}{1+S_{\rm start}}+uL^2 .
\end{equation}
Here $x_{\rm end}$ denotes the point after the last update.
Use only grid levels and $h^2$, testing them all before selection.
The exponential tests are on the actual bounded-movement dynamics,
with zero rates after motion ends. The record bounds are invoked
only where the radius guard has held throughout.

\subsection{The two clocks}

\paragraph{Dyadic blocks in any dimension.}
We first justify the guard. The global decomposition in
Section~\ref{noconfup} applies with $b_n$ replaced by $z_i$,
second moment at most $10 L^2 z_i^{2-q}$ and range $3\lambda_i$.
On every path the cap gives, in each block,
\[
 \sum\eta_i z_i\le2\epsilon,\qquad
 \sum\eta_i^2 z_i^{2-q}\le 3\epsilon^2,\qquad
 \max_i\eta_i\lambda_i\le8\epsilon L^{3/2} .
\]
For the second bound use \eqref{feedback}'s rate calculation and
$\sum P_i\le\epsilon h$. Thus the absolute conditional means and
conditional squares of the stopped distance terms $Y_i$, and the
conditional means of $Z_i$ in the radius proof there, sum to an
absolute constant over all blocks. The increments are bounded by
an absolute constant as well. With test parameter $A'L$ for the
block containing $T$, that proof gives radius at most $C_*L$ through
$T$ except with probability $O(n^{-A})$, increasing $C_*$ if needed.
For the preceding block use twice this guard constant.

Take the window from $n/2$ to $T\in[n,2n)$. The prefix bounds and
$\sum_{\rm rec}\eta_i\le\sum P_i/b$ give
$\epsilon/(2b)\le S_{\rm start}\lesssim1/b$. At each of its two
endpoints choose the first grid level at least
$\max\{b,hb(8/\delta)^{1/q}\}$ in the respective block, or $h^2$
if none exists. By \eqref{manytail} the two extra failure probabilities
sum to at most $\delta/4$; the top fallback uses only interval control.
For $z=x^\star$ the radius estimate gives
$\norm{x_{n/2}-z}^2/(1+S_{\rm start})\lesssim bL^2/\epsilon$.
Thus \eqref{manywindow} bounds the loss by
$O(bL^8+uL^2)$, with $u$ the larger selected level. This is at most
the first announced scale times $O(L^8)$, with failure probability
at most $\delta/4+O(n^{-A})$.

\paragraph{Slots on the line.}
Use the entire clock, initial test, offset and decisions from
Section~\ref{line}, with the present $b,h,\epsilon$. Keep the original
derivative-test radius $4b^{1-q}$. Use \eqref{many} in motion and
continue after $L_0$ steps while $V(b)>b$, for at most another
$L_0$ steps. All queries are in $[-1,1]$. The derivative tests have
error at most $2b$ by the same calculation with $A'L$ in place of
$\ell$ for large $n$. The prefix charge bound gives
$S\le4h/b+o(h^2/b)\le5h/b$. Each continuation step has
$P_i\ge b a$, so $L_0$ such steps would cost at least $h$.
Hence $V_{\rm end}(b)\le b$. For the signed test the conditional
squares sum to $O(L^2\epsilon h^2)$ by \eqref{feedback} and the
charge bound, and each error increment is $O(\epsilon L^{3/2} h)$.
Taking $K=h/L^2$ in the second test, the deviation is $o(h)$.
The extra bias $\sum P_i/h=o(h)$ gives \eqref{signed}.
Thus the lag and termination proof using \eqref{manywindow} at
$u=b$ gives epoch-end loss $O(bL^2)$.

At a specified time use the first grid level at least
$\max\{b,hb(12h/\delta)^{1/q}\}$, with the same fallback.
The event assigning a candidate slot costs at most $3h$.
Conditionally at the slot start the additional failure in
\eqref{manytail} costs at most $\delta/(12h)$ when using a grid
level. Multiplication and summation over the offsets cost at most
$\delta/4$. Apply \eqref{manywindow} with the entering point as
comparator. As in Section~\ref{line}, the preceding epoch controls
the entering gap. This gives the second announced bound times
$O(L^2)$, with failure probability at most $\delta/4+O(n^{-A})$.

\paragraph{Exponents.}
For either clock put $j=0$ in general dimension and $j=1$ on the
line. After division by $b$ the minimum in the announced bound is
\[
 \min\{n^F,n^{-(1-qr)(1+j/q)}\delta^{-1/q}\}
 \le \delta^{-F/[qF+(q+j)(1-qr)]}.
\]
Interpolation gives the inequality, including $qr=1$.
The denominators simplify to those in Theorem~\ref{attainblind}.
Both exponents $c$ are positive. The clocks satisfy
$n\le2T$ and $T\lesssim n L^6$ on the line, while $n\le T<2n$
in the unprojected case. Thus the respective logarithmic powers
$2+6r$ on the line and $8$ in the uniform bound suffice.
Choose $A$ so large that
$Ac/2>4$ for both powers. If $\delta\ge n^{-A/2}$, the exponential
tests in the current and preceding blocks or epochs cost at most
$\delta/2$ for all large $n$. Otherwise the desired bound follows
from the deterministic $O((1+T)^2)$ loss bound by bounded movements
and smoothness. Increasing the constant covers the finitely many
small indices. This completes the proof of Theorem~\ref{attainblind}.

\subsection{Which bounds on the steps cost accuracy?}\label{interpolate}

The rules of Theorem~\ref{attainblind} can satisfy
$\sum_{t\le T}c_t=O(T^r)$ on \emph{every} trajectory.
For the unprojected rule this follows from the charge cap and
$\sum_{\rm rec}\eta_i\le\sum P_i/b$. On the line impose a cap of
$h^2$ per motion, holding still for its remaining rounds if the next
charge would exceed the cap. The prefix estimate including the
prospective charge is $o(h^2)$, so on the regular event nothing
changes. The cap only ends motion earlier on other paths, which
\eqref{manytail} allows. Each motion now spends at most
$(4h+h^2)/b$ in step sizes and there are at most $2J$ slots.
Since $c_i\le\eta_i$, summing the dyadic bounds proves the claim.
Thus placing the sum inside the worst case over histories changes
the answer in Theorem~\ref{limited}.

There is also an exact interpolation for the moment restriction
following Theorem~\ref{limited}. For $1<s<\infty$, require
\[
 \sum_{t\le T}\left\|c_t\ind_{\{0<\norm{g_t}\le1\}}\right\|_{L^s}
 \le C' T^r\log^\kappa(\ee T)
\]
on every instance, with uniform constants for the uniform problem.
Write $a_0=1-qr$ and $k=\min\{q,s/(s-1)\}$. For $\beta<r\le1/q$
the optimal dimension-uniform power is
\begin{equation}\label{momentprice}
 \frac{F}{k(r-a_0)}
 =\max\left\{\frac{F}{q(r-a_0)},\,
                (1-1/s)\frac{F}{r-a_0}\right\}.
\end{equation}
This also gives the optimum in every fixed $d\ge2$ when $s\ge p$.
Indeed the lower bounds follow from Theorem~\ref{noinput} and the
moment argument in Section~\ref{blind}, the latter alone sufficing
in the fixed dimensions just specified.

For attainment replace only the recovery ceiling by
\[
 D_k(v)=a\left(\frac{v}{hb}\right)^{k-1},\qquad d_k(v)=vD_k(v).
\]
Here $a\le D_k(v)\le D_q(v)=D(v)$, and successive $d_k$ have ratio
$2^{k/q}\le2$. The reset, deduction and interval estimates therefore
still hold, with $d_k$ in the drift proof. In particular the estimate
for full recovery at or above $u$ is now
$O(mL^3\epsilon(hb/u)^k)$, since
$d_k(u)=\epsilon h^2 b^q(u/(hb))^k$. Using $1/k$ in place of $1/q$
in the two endpoint choices gives the powers
\[
 \frac{F}{kF+(k+j)a_0},\qquad j=0,1,
\]
respectively. For $j=0$ this is \eqref{momentprice}.

To check the moment budget, consider one deterministic step of the
stopped rule of Section~\ref{fastproof}. Retaining the probability
factor at each full level $v$ gives
\[
 \E[\eta_i^s\ind_{\{\text{full at }v\}}]
 \le C(2a)^s m L^3\epsilon
       \left(\frac{v}{hb}\right)^{(k-1)s-k}.
\]
Since $k\le s/(s-1)$, the exponent is nonpositive. Summing over $v$ costs only
$O((2a)^s)$ since $m^2 L^3\epsilon=O(L^{-1})$.
For partial recovery use
$\eta_i^s\le D_k(b)^{s-1}P_i/b$. The preceding expectation argument
gives $\E P_i\lesssim m^2 L B_*\lesssim a h b$,
so this contribution is $O(a^s h^{1-(k-1)(s-1)})=O(a^s)$.
On the line these estimates hold conditionally at the slot start,
with zero steps during tests and idle rounds. In the unprojected
case use the radius test over the whole block with $A>1$.
Even on failure, $\eta_i\le2a(h/b)^{k-1}$, so removing the guard
adds at most $O((2a)^s)$ to the moment since
$s(k-1)(r-a_0)\le k(r-a_0)\le1$. Thus $\|c_i\|_{L^s}\lesssim a$
throughout the block or epoch. Its length is $O(n/\epsilon)$ and
$na=\epsilon/b$. Dyadic summation proves the stronger budget
\[
 \sum_{i\le T}\|c_i\|_{L^s}\lesssim T^r
\]
without a logarithmic factor or a restriction on the observation size.

On the line this argument attains the unrestricted power for $s\le p$.
At $r=1/q$ it gives the optimum $1/k$ in every dimension for all $s$,
using the line moment lower bound as well. For $s>p$ and
$\beta<r<1/q$ the infimum $c_{1,s}$ on the line still satisfies only
\[
 \max\left\{\frac{F}{1-qa_0},\frac{F}{kr}\right\}
 \le c_{1,s}\le \frac{F}{k(r-a_0)+a_0}.
\]
The upper bound is strictly larger than both lower bounds because
$1<k<q$ and $0<a_0<r/2$.

\section{The remaining gap in fixed dimension}

Without $\delta$, Theorems~\ref{noinput} and~\ref{attainblind}
place the optimum in dimension $d$ between the root of
\eqref{freefinite} and $c_{\rm unif}$. These endpoints agree at
$r=1/q$. For $\beta<r<1/q$, the upper endpoint is strictly above
the root for finite $d$, and on the line the lower endpoint is exact.

Return to adaptive rules with $\delta$ supplied. For a prescribed
$d\ge2$ the width of \eqref{gap} is
\[
 \frac{F(q-1)}{q(q^{d+1}-1)} .
\]
It vanishes through $r=\beta$. Above that breakpoint neither endpoint is established as sharp for the prescribed dimension. For instance, at $p=2$, $r=1/2$ and $d=2$ the width is $1/28$.

There is a limit to improving Lemma~\ref{progress} by changing only the displacement powers. Smoothness at a minimizer requires distance at least $\sqrt{2b}$ for a gap above $b$, explaining the initial scale $\gamma_0=1/2$.
For $D_j=b^{\gamma_j}$, the correction probability at level $j$ is of order $(b/D_j)^q$ and is multiplied by $D_{j+1}$ in the progress estimate. The final integrated entry has no such factor, so take $\gamma_d=0$.
If $A=\max_{0\le j<d}(q\gamma_j-\gamma_{j+1})$, multiplication by $q^{-j-1}$ and summation give
\[
 \frac12\le A\sum_{i=1}^d q^{-i}=A\frac{1-q^{-d}}{q-1}.
\]
The scales of Section~\ref{lower} attain equality. For finite $d$ this gives $A_d>(q-1)/2$. The calculation optimizes only this particular progress estimate.

The line search also relies on geometry specific to one dimension. Projecting $(2,1)$ onto the strip $|x_1|\le1$ gives $(1,1)$, which cannot be produced from the origin by scaling $(2,1)$. Moreover, a transverse displacement can spoil the loss at many points along a path. The argument bounding the number of candidate slots then has no immediate analogue.

\subsection*{Formalization}

The Lean~4 companion proves Theorems~\ref{main},
\ref{preset}, \ref{noinput} and~\ref{limited} and
Lemmas~\ref{progress}--\ref{compare}. Its upper
bounds allow the conditional oracle in \eqref{oracle}. For
Theorem~\ref{main} the uniform rule permits recovery in early blocks
and uses $C=2\cdot10^{21}$ and $\nu=2$. On the line, two opposite
sweeps share a random offset. Motion uses a recovery record in
Theorem~\ref{main} and a linear taper in Theorem~\ref{limited}.
For $r>0$ the schedules proving Theorem~\ref{preset} use steps
$1/(4t\,b(t))$, radii $4b(t)^{1-q}$ and $\nu=3$.

The proofs of Lemmas~\ref{fixed} and~\ref{compare} give $16$ and
$400$, respectively. The preassigned record is the adaptive record
with $(\epsilon,h)$ replaced by $(\epsilon h,1)$.
The file \texttt{SCOPE.md} describes the hypotheses and constructions.
The upper bounds in Theorem~\ref{attainblind}, the moment
bounds in Sections~\ref{blind} and~\ref{interpolate}, and
Appendix~\ref{packing} have analytic proofs only. In particular, the formal lower bounds without a confidence
input do not certify the multiscale rule attaining them.

\subsection*{Finite checks}

The accompanying \texttt{verify.py} checks the exponent identities
and enumerates examples of the coupled oracle, recovery record,
window comparison and offset count. For Theorem~\ref{preset} it tests
sign reversal under common future noise and the partition used to
charge the selected draws. The script separately enumerates
the two joint probabilities in Appendix~\ref{packing} and checks
the layer exponents in Theorem~\ref{noinput} and the excess-distance
and taper estimates in Theorem~\ref{limited}. For Theorem~\ref{attainblind}
it tests the record deductions, reset condition and exponent identities,
including the interpolation in Section~\ref{interpolate}.
These examples are independent of the general proofs.

\appendix
\section{A packing comparison without convexity}\label{packing}

This auxiliary argument illustrates the role of convexity for the global objective gap. Keep the smoothness, radius and noise bounds but allow arbitrary adaptive queries and an arbitrary final estimate $\widehat x$.
For small $s>0$, pack $M\ge c_d s^{-d}$ disjoint open balls $B_y$ of radius $s$ inside the unit ball using a grid in an inscribed cube. For one unknown center $y$ set
\[
 f_y(x)=-\frac{s^2}{16}\bigl(1-\norm{x-y}^2/s^2\bigr)_+^2 .
\]
Inside the ball the gradient is $(x-y)(1-\norm{x-y}^2/s^2)/4$.
It vanishes continuously at the boundary and the interior Hessian has operator norm at most one. Integration along lines gives global $1$-smoothness. Return $\nabla f_y(x_t)/P$ when a fresh Bernoulli coin $I_t$ of mean $P=Ks^q$ equals one, and return zero otherwise. Since $\norm{\nabla f_y}\le s/4$, the same moment calculation as in Lemma~\ref{progress} applies for sufficiently large $K$.

Choose $Y$ uniformly among the centers, with $Y$, the algorithm seed and the coin sequence mutually independent. Define $x_t^0$ and $\widehat x^0$ by \emph{feeding zeros} to the seeded algorithm at every draw. These random variables depend only on the seed. This construction does not condition on having observed zeros.
Call a nonzero reply informative and let $A$ be the event of at least one such reply through time $T$.
Before the first informative reply, actual queries coincide with $x_t^0$. On $A^c$ the output equals $\widehat x^0$. Independence and disjointness therefore give the joint bounds
\[
 \begin{aligned}
 \Pr(A)&\le\sum_{t=1}^T\Pr(I_t=1,\ x_t^0\in B_Y)\le TP/M,\\
 \Pr(A^c,\ \widehat x\in B_Y)&\le\Pr(\widehat x^0\in B_Y)\le1/M .
 \end{aligned}
\]
In particular, this argument requires no uniform posterior on centers after any observed history. Outside $B_Y$ the gap is $s^2/16$.
With $s=\kappa_d T^{-1/(q+d)}$ and $\kappa_d$ sufficiently small, $(TP+1)/M\le1/2$ for all large $T$.
Some fixed center thus forces gap at least $s^2/16$ with probability at least $1/2$.
This excludes $r>2/(q+d)$ at fixed confidence in this larger objective class. The loss here measures global suboptimality and gives no stationarity conclusion.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}